\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage{enumitem}
\usepackage[hidelinks,breaklinks=true,hypertexnames=false]{hyperref}
\usepackage{xurl}
\usepackage{accsupp}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\osc}{osc}

\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\den}{\Theta_*}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cD}{\mathcal D}

\newcommand{\copyeq}[2]{\BeginAccSupp{method=escape,ActualText={\detokenize{#1}}}#2\EndAccSupp{}}
\setlist{itemsep=2pt,topsep=4pt}
\title{Besicovitch's Half-Density Problem\\
in One and Higher Dimensions}
\author{Akihiro Koide\\[2pt]\small
\href{https://orcid.org/0009-0002-8391-3480}{ORCID: 0009-0002-8391-3480}}
\date{}
\hypersetup{pdftitle={Besicovitch's Half-Density Problem in One and Higher Dimensions},pdfauthor={Akihiro Koide}}
\begin{document}
\maketitle

\begin{abstract}
For every pair of integers $2\le d<n$ we construct a compact purely
$d$-unrectifiable set in $\R^n$ of positive finite Hausdorff measure
whose lower $d$-density is at least $41/80$ almost everywhere.
This disproves the higher-dimensional half-density conjecture.
The example is a planar Cantor set times a cube. We compare the
mass of arbitrary sets of fixed diameter with that of balls.
For length, we bound twice the lower density on the purely unrectifiable
part by the local distortion into $L^1$. This proves the strict
half-density criterion in every real normed plane and in separable real $L^p$ for
$1\le p\le2$. It can fail in finite-dimensional uniformly convex
spaces. At distortion below $1+\eta$ from a planar set we obtain
an excess of order at least $\eta^3$. Finally, the supremal essential lower density for
purely unrectifiable compact metric spaces of positive finite length
is unchanged if one restricts to uniformly $1$-regular subsets of
finite-dimensional even-power norms.
\end{abstract}

\setcounter{tocdepth}{1}
\begingroup
\small
\renewcommand{\addvspace}[1]{\vskip .29em}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

How much of a small ball must a set occupy before its mass forces
rectifiability? Besicovitch's question for length in the plane asks
whether a lower density strictly greater than one half almost everywhere
is enough. In higher dimensions a product with a Euclidean cube might
seem to preserve the same threshold. We show that already the product
of a planar Cantor set with a single interval gives strict excess over
one half in Euclidean three-space.

We use open balls and the normalization
\[
 \begin{aligned}
 \HH^d(A)&=\lim_{h\downarrow0}\inf\left\{\sum_i(\diam U_i)^d:
           A\subset\bigcup_i U_i,\quad\diam U_i<h\right\},\\
 \den^d(E,x)&=\liminf_{r\downarrow0}
           \frac{\HH^d(E\cap B(x,r))}{(2r)^d}.
 \end{aligned}
\]
Covers are countable. Equivalently, for the usual volume-normalized
Hausdorff measure one divides by the volume of a Euclidean $d$-ball.
Length means $\HH^1$, and $\LL^1$ denotes Lebesgue measure.
A countably $d$-rectifiable set is covered up to an $\HH^d$-null set
by countably many Lipschitz images of subsets of $\R^d$. A purely
$d$-unrectifiable set meets every such image in an $\HH^d$-null set.
For $d=1$ we sometimes omit the dimension.

\subsection{A strict excess in every higher dimension}

Let $\sigma_{d,n}$ be the infimum of the numbers $\sigma$ such that
every Borel $E\subset\R^n$ of positive finite $\HH^d$-measure with
$\den^d(E,x)>\sigma$ almost everywhere is countably $d$-rectifiable.
For the planar problem posed by Besicovitch
\cite[p.~329]{Bes}, Dickinson \cite[pp.~371--373]{Dick} gave
a purely unrectifiable example at equality. Capdevila Jov\'e \cite[pp.~2--3]{Cap}
formulates the higher-dimensional conjecture $\sigma_{d,n}=1/2$
and gives examples at equality in codimension one. Bate
\cite[Theorems~1.1 and~1.2]{Bate} obtained a product of density one
in the infinite-dimensional space $\ell_1$, using the sum metric.
Here we use Euclidean distance, already in codimension one.

\begin{theorem}\label{th:euclidean}
Let $\copyeq{C = set of all sum_(j>=1) 4^(-j) xi_j for xi_j = 0 or 1}{C=\{\sum_{j\ge1}4^{-j}\xi_j:\xi_j\in\{0,1\}\}}$ and
$\copyeq{P = (sqrt(3)/2) (4C x 2C)}{P=(\sqrt{3}/2)(4C\times2C)}$. For integers $2\le d<n$ put
$\copyeq{E_d = P x [0,1]^(d-1)}{E_d=P\times[0,1]^{d-1}}$ in a coordinate $\R^{d+1}\subset\R^n$.
This compact set is purely $d$-unrectifiable, $\copyeq{0 < H^d(E_d) < infinity}{0<\HH^d(E_d)<\infty}$,
and
\begin{equation}\label{eq:main}
 \copyeq{Theta_*^d(E_d,x) >= 41/80 for x in P x (0,1)^(d-1)}
 {\den^d(E_d,x)\ge\frac{41}{80}
       \qquad\bigl(x\in P\times(0,1)^{d-1}\bigr).}
\end{equation}
In particular $\sigma_{d,n}\ge41/80$.
\end{theorem}

The difficulty is that a lower bound on the mass of balls need not
give the desired comparison with Hausdorff measure. On $P\times[0,1]$
we control the mass of every cover element by grouping four vertical
sections at a time. The key gain comes from the difference between
the lengths of the diagonals in these groups, averaged without any
assumption on which sections are occupied. For balls the worst centre
is a corner of $P$, and concavity reduces the estimate to finitely many
radii.
A layer integral then propagates exactly the same ratio to every
higher dimension. Sections~\ref{sec:product}--\ref{sec:ball} give the
proof. Section~\ref{sec:short} gives a short arithmetic check of
strict excess. We do not claim that $41/80$ is optimal.

\subsection{Where the length criterion holds}

For length, Preiss and Ti\v{s}er \cite{PT} obtained an upper threshold
$(2+\sqrt{46})/12$ in metric spaces. De Lellis, Glaudo, Massaccesi
and Vittone \cite[Theorem~1.3]{DGMV} proved the planar bound $7/10$.
The recent preprint of Wang and Zhao \cite[Theorems~1.1 and~1.3]{WZ}
proves the strict half-density criterion in Hilbert spaces and gives
a counterexample in $c_0$. Their Gaussian width argument suggests
asking which finite metric information suffices for the positive
result.

Let $c_1(Y)$ denote the supremum over finite subsets of $Y$ of the
least distortion of an embedding into $L^1$, with value one for sets
of cardinality at most one. Distortion is the ratio of upper to lower
Lipschitz constants. Section~\ref{sec:prelim} gives the equivalent
form in terms of cuts. The limit below exists by monotonicity.

\begin{theorem}\label{th:cut}
Let $E$ be a Borel set of finite length in a complete separable metric
space, and let $P\subset E$ be a purely $1$-unrectifiable Borel set.
Then
\begin{equation}\label{eq:local}
 \copyeq{2 Theta_*^1(E,x) <= lim_(r->0+) c_1(P intersect B(x,r)) for H^1-a.e. x in P}
 {2\den^1(E,x)\le\lim_{r\downarrow0} c_1(P\cap B(x,r))
                     \quad\text{for }\HH^1\text{-almost every }x\in P.}
\end{equation}
\end{theorem}

The same metric measures both the length and the balls on the left.
In particular the strict criterion holds for every normed plane and
for $L^p$, $1\le p\le2$, as detailed in Corollary~\ref{cor:lp}.
Example~\ref{ex:equal} shows equality on a purely unrectifiable
compact set in $\ell_1^2$. A direct sum of all cut widths can diverge.
We work with widths of finite samples. Two internally disjoint paths
allow independent transport of each sample to a common set without
increasing the number of samples there. This gives a loss linear in the
metric distortion. We use the covering strategy of \cite[\S3]{WZ}
with this new width in Sections~\ref{sec:prelim}--\ref{sec:close}.

\subsection{Failure under small changes of metric}

A gap above one half can disappear under arbitrarily small distortion
if the size of the gap is allowed to vary. We write $\ell_p^N$ for
$\R^N$ with the usual $p$-norm.

\begin{theorem}\label{th:smooth}
For each
\begin{equation}\label{eq:theta0}
 \copyeq{theta < theta_0 = (125 - 17 sqrt(41))/32 = 0.50459024886...}
 {\theta<\theta_0:=\frac{125-17\sqrt{41}}{32}=0.50459024886\ldots}
\end{equation}
there are positive integers $m,N$ and a compact purely unrectifiable
$X\subset\ell_{2m}^N$ of positive finite length with
$\copyeq{inf_(x in X) Theta_*^1(X,x) > theta}{\inf_{x\in X}\den^1(X,x)>\theta}$.

For each $0<\beta<1/8$ and all sufficiently small $\eta>0$, there
also exist positive integers $m,N$ and a compact purely unrectifiable
$X\subset\ell_{2m}^N$ of positive finite length such that
\begin{equation}\label{eq:nearplane}
 \copyeq{inf_(x in X) Theta_*^1(X,x) > 1/2 + beta eta^3, Dist(Psi) < 1+eta}
 {\inf_{x\in X}\den^1(X,x)>\frac12+\beta\eta^3,\qquad
       \operatorname{Dist}(\Psi)<1+\eta}
\end{equation}
for an embedding $\copyeq{Psi: X -> R^2}{\Psi:X\to\R^2}$ with the Euclidean target norm.
Here $\operatorname{Dist}(\Psi)$ denotes distortion.
\end{theorem}

The two assertions have different quantifiers. In \eqref{eq:nearplane}
the excess must tend to zero. Indeed $c_1(X)\le 1+\eta$ by the
planar embedding and the cut representation of the plane in the
proof of Corollary~\ref{cor:lp}.
Theorem~\ref{th:cut} bounds the excess by $\eta/2$ almost everywhere.
We do not determine the optimal order between the cubic and linear
bounds. The embedding compares the set $X$ alone with a planar set.
We adapt the tents and dyadic
deformations of \cite[\S4]{WZ}, add a metric term controlling planar
separation and give finite coordinates explicitly in
Sections~\ref{sec:half}--\ref{sec:real}.

\subsection{An extremal reduction for length}

Let $\Theta$ be the supremum, over all purely $1$-unrectifiable
compact metric spaces $X$ of positive finite length, of
$\operatorname*{ess\,inf}_{x\in X}\den^1(X,x)$ with respect to length.

\begin{theorem}\label{th:theta}
There are absolute constants $c,C>0$ such that
\begin{equation}\label{eq:theta}
 \copyeq{Theta = sup_(m,N,X) ess inf_(x in X) Theta_*^1(X,x) >= theta_0}
 {\Theta=\sup_{m,N,X}\ \operatorname*{ess\,inf}_{x\in X}
             \den^1(X,x)\ge\theta_0,}
\end{equation}
where on the right $X$ ranges over the same class restricted to
subsets of $\ell_{2m}^N$ satisfying $\copyeq{cr <= H^1(B_X(x,r)) <= Cr}{cr\le\HH^1(B_X(x,r))\le Cr}$
for all $x\in X$, $\copyeq{0 < r <= diam X}{0<r\le\diam X}$, and $\copyeq{H^1(X) <= C diam X}{\HH^1(X)\le C\diam X}$.
For an approximation within $\epsilon>0$, the integers $m,N$ can be
bounded in terms of $\epsilon$ alone.
\end{theorem}

The relevance of the common constants $c,C$ is that a maximizing
sequence can be taken with the same linear ball estimates, even
if the original spaces have no uniform regularity. The reduction
has two parts. A packing bound for variable radii gives
an almost isometric embedding into finite-dimensional $\ell_\infty$
(Theorem~\ref{th:embed}). Its proof occupies
Sections~\ref{sec:univ}--\ref{sec:colour} and uses the interval
approximation estimate of David and Schul \cite{DS}. A second
construction in Section~\ref{sec:reg} fills deficits of length by
smaller copies of the same space, preserving the entire distribution
of lower densities. Neither the exact value of $\Theta$ nor attainment
of the supremum is assumed.

\section{A product construction in codimension one}\label{sec:product}

A small diameter limits how much of a set can fit in a cover element.
A ball, on the other hand, takes a different amount from each vertical
fibre. We will compare these two quantities for the same measure.

\subsection{Passing from diameter bounds to density}

Write $D(A)=\diam A$ and $D(\varnothing)=0$. Let $\tau$ be a finite
Borel measure on a compact set $S$ in Euclidean space. Suppose that, for
some positive $s,A,B$,
\begin{equation}\label{eq:two}
 \copyeq{tau(K) <= A R^s if diam(K) <= 2R, tau(B(p,r)) >= B r^s}
 {\tau(K)\le A R^s\quad(D(K)\le 2R),\qquad
  \tau(B(p,r))\ge B r^s.}
\end{equation}
The first bound is for all compact $K\subset S$ and all sufficiently
small $R$, with a common upper cutoff. The second is for all sufficiently
small $r$ at the point in question. We take balls to be open.
Intersecting each cover element with $S$ and taking its closure
preserves the diameter bound. Summing and passing to the limit gives
\begin{equation}\label{eq:ratio}
 \HH^s|_S\ge (2^s/A)\tau,\qquad
 \den^s(S,p)\ge B/A.
\end{equation}
Singletons have zero $\tau$-mass by the first bound.

\begin{lemma}\label{lem:product}
For $S\times[0,1]$ and $\tau\otimes\LL^1|_{[0,1]}$, increase $s$
by one in \eqref{eq:two} and multiply both $A$ and $B$ by
\[
 J_s=2\int_0^1(1-t^2)^{s/2}\,\dd t .
\]
The assertion for balls holds at $(p,v)$ for $0<v<1$.
\end{lemma}

\begin{proof}
Let $K$ be a compact subset of the product of diameter at most $2R$.
Write $K_x$ for its vertical section and $a(x)=\LL^1(K_x)/2$.
The function $a$ is upper semicontinuous, by compactness and outer
regularity. If $a(x),a(y)>t$, the two sections each span an interval of
length greater than $2t$. Some two points, one in each section, differ
in height by more than $2t$. Indeed the two extreme cross differences
sum to the sum of the spans. Thus
\[
 \copyeq{diam(closure of the set of x with a(x)>t) <= 2 sqrt(R^2-t^2), 0 <= t < R}
 {D\big(\overline{\{x:a(x)>t\}}\big)\le 2\sqrt{R^2-t^2},\qquad 0\le t<R.}
\]
Layer integration bounds the product mass by
$2A\int_0^R(R^2-t^2)^{s/2}\,\dd t=J_s A R^{s+1}$.
For a ball of radius $r<\min(v,1-v)$ the horizontal section at height
$v+t$ is the old ball of radius $\sqrt{r^2-t^2}$ when $|t|<r$.
Integration gives the other bound with the same factor.
\end{proof}

The cancellation in the ratio is the reason it suffices to work in
$\R^3$. No identity for the Hausdorff measure of a product of
unrectifiable sets is required.

\subsection{The two alternating coordinates}

Let $V=\{0,1\}^{\{0,1,\ldots\}}$ carry the fair product probability $\mu$.
Put $\alpha=\sqrt 3/2$, $\ell_i=2^{-i}$, and let $e_0,e_1$ be the two
coordinate unit vectors of the plane. Set
\begin{equation}\label{eq:cantor}
 \copyeq{F(y) = alpha sum_(i>=0) 2^(-i) y_i e_(i mod 2), P = F(V) = alpha (4C x 2C)}
 {F(y)=\alpha\sum_{i\ge0}\ell_i y_i e_{i\bmod 2},\qquad
 P=F(V)=\alpha(4C\times 2C),}
\end{equation}
where $C=\{\sum_{j\ge1}4^{-j}\xi_j:\xi_j\in\{0,1\}\}$.
A cylinder of prefix length $i$ has mass $\ell_i$. After removing the
prefix, its image is a scaled copy of $P$, with the two axes exchanged
when $i$ is odd. If $i$ is the first differing digit, then
\begin{equation}\label{eq:scales}
 \ell_i/\sqrt 3\le |F(y)-F(z)|\le \sqrt{5/3}\,\ell_i .
\end{equation}
In the leading coordinate the subsequent terms can cancel at most
$\alpha\ell_i/3$. The two full coordinate spans are
$4\alpha\ell_i/3$ and $2\alpha\ell_i/3$.

Write $E_d=P\times[0,1]^{d-1}$ and
$\tau=F_\#\mu\otimes\LL^1|_{[0,1]}$ on $E_2$.
The two estimates proved in Sections~\ref{sec:diam} and~\ref{sec:ball} are
\begin{equation}\label{eq:targets}
 \copyeq{tau(K) <= (59/30)R^2 for diam(K) <= 2R, tau(B(p,r)) >= (1007957/1000000)r^2}
 {\tau(K)\le \frac{59}{30}R^2\quad(D(K)\le2R),\qquad
  \tau(B(p,r))\ge \frac{1007957}{1000000}r^2.}
\end{equation}
The lower bound holds when $p=(F(y),v)$ and
$0<r<\min(v,1-v)$.

\begin{proof}[Deduction of Theorem~\ref{th:euclidean} from \eqref{eq:targets}]
The $2^i$ cylinders and a grid of mesh $\ell_i$ in the remaining
coordinates cover $E_d$ by $2^{id}$ sets of diameter at most
$\sqrt{5/3+d-1}\,\ell_i$. This gives finiteness. On each face of the
cube one saves a factor of $2^i$, so $P\times\partial[0,1]^{d-1}$ is
$\HH^d$-null. This last observation is needed since domination of the
product measure in \eqref{eq:ratio} only goes in one direction.
By \eqref{eq:ratio} and Lemma~\ref{lem:product} the measure is
positive, and at every point over the interior of the cube we obtain
\[
 \copyeq{Theta_*^d(E_d,x) >= (30/59)(1007957/1000000) = 41/80 + 121/5900000}
 {\den^d(E_d,x)\ge \frac{30}{59}\frac{1007957}{1000000}
 =\frac{41}{80}+\frac{121}{5900000}.}
\]

Both one-dimensional coordinate projections of $P$ have length zero,
as is seen by covering $C$ by $2^i$ intervals of length $4^{-i}/3$.
Consequently every coordinate $d$-projection of $E_d$ has zero
$d$-volume. The coordinate-minor test, also used for exceptional parts
of rectifiable products in \cite[p.~5]{Koide}, gives pure
unrectifiability here. Indeed, extend a Lipschitz parametrization
coordinatewise to $\R^d$. On the preimage of $E_d$, the area formula
applied to every coordinate projection makes every maximal minor zero
almost everywhere. The area formula for the parametrization itself
\cite[\S3.2.3]{Fed} then gives zero $\HH^d$-measure for its image there.
The choice of normalization does not affect null sets. Appending zero
coordinates preserves all these arguments.
\end{proof}

\section{The mass of a set of prescribed diameter}\label{sec:diam}

We prove the first inequality in \eqref{eq:targets}. A pairing suffices
for some diameters. For the others we need to control configurations
in which one or more sections are empty.

\subsection{Sections over a common prefix}

Fix $R>0$ and a compact $K\subset E_2$ of diameter at most $2R$.
If the projection onto $P$ is a singleton or empty there is nothing
to prove. Otherwise remove the longest common prefix of the sequences
in this projection. Let its length be $i$. In the remaining coordinates
write $K_y$ for the vertical section indexed by $y\in V$, and put
\[
 x=\frac{\ell_i}{2R},\qquad b_y=\frac{\LL^1(K_y)}{2R},
 \qquad D_{yy'}=|F(y)-F(y')|.
\]
Thus $0\le b_y\le1$, and a missing section has $b_y=0$. The same
extreme-point argument as in Lemma~\ref{lem:product} gives
\begin{equation}\label{eq:section}
 \tau(K)=2R\ell_i\,\E b_y,\qquad
 b_y+b_{y'}\le 2\sqrt{1-x^2D_{yy'}^2}\quad(K_y,K_{y'}\ne\varnothing).
\end{equation}
Indeed the maximum vertical difference is at least half the sum of
the spans. If the radicand is negative the two sections cannot both
be present. Our objective is
\begin{equation}\label{eq:goal}
 \copyeq{2x E b_y <= 59/60}{2x\,\E b_y\le \frac{59}{60}.}
\end{equation}
Indeed, $\tau(K)/R^2=4x\,\E b_y$. Only the last case will use
maximality of the prefix. We write $z=x^2$ throughout this section.

\subsection{The gain from unequal diagonals}

Flip the first two digits together, or flip all the subsequent digits
together. These two involutions commute and preserve $\mu$. Up to
translation their four images in the plane are $(\pm p\pm q)/2$,
with independent choices of signs. For independent fair signs
$\epsilon_j=2y_j-1$, one can take
\[
 p=\alpha(\epsilon_0,\epsilon_1/2),\qquad
 q=\alpha\sum_{j\ge2}2^{-j}\epsilon_j e_{j\bmod 2}.
\]
The squared lengths of the two diagonals are $H+\Delta$ and $H-\Delta$,
where $c=|p|^2=15/16$, $H=c+|q|^2$ and $\Delta=2p\cdot q$. We need
\begin{equation}\label{eq:H}
 \copyeq{185/192 <= H <= 25/24, abs(Delta) <= 5/8, E H = 1, E Delta^2 = 51/320}
 {\frac{185}{192}\le H\le\frac{25}{24},\qquad
 |\Delta|\le\frac58,\qquad \E H=1,\qquad \E\Delta^2=\frac{51}{320}.}
\end{equation}
Indeed, the first tail digit on each axis dominates the rest, giving
$\alpha/6\le |q_0|\le\alpha/3$ and $\alpha/12\le |q_1|\le\alpha/6$.
The two coordinate variances are $\alpha^2\sum_{i\ge1}16^{-i}=1/20$
and $1/80$, respectively. The last identity follows from independence
and $4\alpha^2(1/20+1/320)=51/320$.

Write $B$ for $x/2$ times the sum of the four $b$'s, so
$\E B=2x\,\E b_y$. When all four sections are present, the two diagonal
pairs in \eqref{eq:section} give, with $a=1-Hz$,
\[
 \copyeq{B <= x (sqrt(a+Delta z) + sqrt(a-Delta z))}
 {B\le x\big(\sqrt{a+\Delta z}+\sqrt{a-\Delta z}\big).}
\]
Averaging the squared diagonal lengths alone would give
$B^2\le 4za$. Near $z=1/2$ the expectation of this bound can be one.
We retain the difference between the diagonals. For $a>0$,
\begin{equation}\label{eq:diag}
 \copyeq{B^2 <= 2z(a + sqrt(a^2 - Delta^2 z^2)) <= 4za - Delta^2 z^3/a}
 {B^2\le 2z\big(a+\sqrt{a^2-\Delta^2z^2}\big)
       \le 4za-\frac{\Delta^2 z^3}{a}.}
\end{equation}
This uses $\sqrt{1-t}\le1-t/2$ for $0\le t\le1$.

If three sections are present, two are joined by an edge parallel to
$p$. Apply \eqref{eq:section} to this pair and use $b_y\le1$ for the
third. Since $\sqrt t\le t+1/4$ and $2\sqrt z\le 1+z$,
\begin{equation}\label{eq:three}
 B\le\frac x2+\sqrt{z(1-cz)}
 \le\frac12+\frac54 z-\frac{15}{16}z^2\le\frac{11}{12}.
\end{equation}
When at most two sections are present, $B\le x$.

\paragraph{Small scales, $0<z\le 2/5$.}
Here $2\sqrt{1-Hz}\ge\sqrt{7/3}>3/2$. Thus the bound
$B\le 2x\sqrt{1-Hz}$ also covers the missing-section cases, in
which $B\le 3x/2$. By \eqref{eq:H},
$(\E B)^2\le \E B^2\le4z(1-z)\le24/25<(59/60)^2$.

\paragraph{The critical range, $2/5\le z\le 81/100$.}
Put $v=\min(z,13/25)$. We claim that irrespective of the occupied
sections,
\begin{equation}\label{eq:envelope}
 \copyeq{B^2 <= 4v(1-Hv) - Delta^2 v^3/(1-cv), v = min(z,13/25)}
 {B^2\le 4v(1-Hv)-\frac{\Delta^2 v^3}{1-cv}.}
\end{equation}
For four sections $a\ge1-(25/24)(81/100)>0$ and $a\le1-cz$.
Use \eqref{eq:diag}, observing that $4z(1-Hz)$ is decreasing for
$z\ge13/25$ by $2(185/192)(13/25)>1$, while $z^3/(1-cz)$ is
increasing. For the other cases $B\le11/12$ since $x\le9/10$.
The right side of \eqref{eq:envelope} is bounded below by
\[
 4v(1-25v/24)-\frac{25v^3}{64(1-cv)}.
\]
This function is concave on $[2/5,13/25]$, since $v^3/(1-cv)$
has a power series with nonnegative coefficients there. Its endpoint
values $67/75$ and $52039/61500$ both exceed $(11/12)^2$.
This proves the claim.

We can now average over the full product probability without
conditioning on occupancy. By \eqref{eq:H} and \eqref{eq:envelope},
\[
 (\E B)^2\le \E B^2\le 4v(1-v)-f(v),\qquad
 f(v)=\frac{51}{320}\frac{v^3}{1-cv}.
\]
At $v_0=8/17$ the convex function $f$ has value $48/1615$ and
slope $s=432/1805$. Subtracting its tangent line and completing
the square gives
\[
 \copyeq{(E B)^2 <= 1 - 48/1615 - s(1/2-v_0) + s^2/16 = 53548673/55386425 < (59/60)^2}
 {(\E B)^2\le 1-\frac{48}{1615}-s(1/2-v_0)+\frac{s^2}{16}
 =\frac{53548673}{55386425}<\left(\frac{59}{60}\right)^2.}
\]

\subsection{Rectangles and a fold}

\paragraph{Range $9/10\le x\le 11/10$.}
Keep the tail fixed and now vary the first two digits separately.
This gives a rectangle with sides $\alpha,\alpha/2$. Define $B$
by the same normalized sum on this rectangle. Four occupied corners
give $B\le 2x\sqrt{1-cx^2}$, which is decreasing on the range where
it is defined and less than $9/10$ at $x=9/10$. For three corners
there is an occupied diagonal of squared length $c$, so
\eqref{eq:three} applies. With two occupied corners use the shortest
side. Even with just one corner, the resulting bound holds:
\[
 B\le x\sqrt{1-3x^2/16}
 \le\frac{11}{10}\sqrt{1-\frac{363}{1600}}<\frac{59}{60}.
\]
The middle inequality follows by monotonicity on this interval.

\paragraph{Range $11/10\le x\le 2/\sqrt3$.}
For each tail $t$ following the first digit let
$\beta_t=b_{0t}+b_{1t}$. If both sections are occupied, then
$\beta_t\le 2\sqrt{1-3x^2/4}\le \sqrt{37}/10$. In particular
$\beta_t\le1$ in all cases. Pair $t$ with the tail $t'$ obtained
by flipping its first two digits. We have
\[
 \beta_t+\beta_{t'}\le2\sqrt{1-15x^2/64}.
\]
Indeed, if each tail has just one occupied section, their squared
planar distance is $15/64$ for equal leading digits and at least
$1/3$ otherwise by \eqref{eq:scales}. If one tail gives two sections
or none, use $1+\sqrt{37}/10<\sqrt{11}/2$, the minimum of the right
side. Averaging this pair and using monotonicity yields
\[
 2x\,\E b_y=x\,\E\beta_t\le x\sqrt{1-15x^2/64}
 \le\sqrt{11/12}<59/60.
\]

\paragraph{Range $x>2/\sqrt3$.}
By maximality of the prefix the projection uses both first digits,
so \eqref{eq:scales} gives $x\le\sqrt3$. Two sequences with the same
tail and opposite first digits are at distance $\alpha>1/x$. Thus for
each tail at most one of their sections is present.

Replace the first digit of every sequence by zero, retaining the
vertical coordinate. The image is compact and has the same mass
because the two digits have the same weight and the sections do not
collide. The operation cannot increase distances. For unequal first
digits the old first-coordinate separation was at least $2\alpha/3$
in normalized units, and the new one is at most $\alpha/3$. The
other coordinate is unchanged. For equal first digits one has a
translation. The image now lies over a cylinder one level deeper.
There the scale parameter is $x/2\le\sqrt3/2$, and the estimates for
$x\le 9/10$ apply even if that cylinder is not minimal. This proves
\eqref{eq:goal} and the diameter bound.

\section{The mass of every ball}\label{sec:ball}

\subsection{The corner and the first nonzero digit}

Fix $p=(F(y),v)$ and $0<r<\min(v,1-v)$. Digitwise addition modulo
two, $z\mapsto z\oplus y$, preserves $\mu$. The triangle inequality
in each axis gives
\[
 |F(z)-F(y)|\le |F(z\oplus y)-F(0)|.
\]
Thus the smallest ball mass at height $v$ occurs over the corner
$F(0)$. At that corner, conditional on the first one occurring at
position $i$, the squared planar distance is distributed as $\ell_i^2 W$,
where
\begin{equation}\label{eq:law}
 \copyeq{W = (3/4)((1+C_1)^2+4C_2^2), C_k = sum_(j>=1) 4^(-j) xi_(k,j)}
 {W=\tfrac34\big((1+C_1)^2+4C_2^2\big),\qquad
 C_k=\sum_{j\ge1}4^{-j}\xi_{k,j}}
\end{equation}
for independent fair bits $\xi_{k,j}$. The even and odd offsets
from $i$ give the two independent sums. In particular
$3/4\le W\le5/3$.

Choose $i$ such that $1/\sqrt3\le u=\ell_i/r\le2/\sqrt3$. The
ratio of the endpoints is two. Since $r<1/2$, such an $i\ge0$
exists. The layer of first ones at $i+j$ has probability
$\ell_{i+j}/2$. Its vertical section in the ball has length
$2r\sqrt{(1-4^{-j}u^2W)_+}$, where $t_+=\max(t,0)$. Hence
\begin{equation}\label{eq:radial}
 \copyeq{tau(B(p,r))/r^2 >= sum_(j>=0) 2^(-j) u E sqrt((1-4^(-j)u^2 W)_+)}
 {\frac{\tau(B(p,r))}{r^2}\ge
 \sum_{j=0}^{\infty}2^{-j}u\,
     \E\sqrt{(1-4^{-j}u^2W)_+}.}
\end{equation}
This estimate discards any earlier layers. Open endpoints of a
vertical section have no effect on its length.

\subsection{A tail estimate and a finite minimum}

For $m_k=\E C_1^k$, the distributional recursion
$4C_1\overset{\rm law}=\xi+C_1'$ with independent terms gives
\[
 \copyeq{m_0 = 1, m_k = (sum_(0<=j<k) binom(k,j) m_j)/(2(4^k-1)) for k>=1}
 {m_0=1,\qquad
 m_k=\frac{\sum_{j<k}\binom{k}{j}m_j}{2(4^k-1)}
 \quad (k\ge1).}
\]
Inserting $m_1,\ldots,m_4$ in \eqref{eq:law} yields
$\E W=7/6$ and $\E W^2=2573/1800$.
Write $v=u^2$ in the rest of the calculation. Keep the first two
layers of \eqref{eq:radial} separate. In every layer $j\ge2$ we have
$t=4^{-j}vW\le5/36$, so
\[
 \sqrt{1-t}=1-\frac t2-\frac{t^2}{2(1+\sqrt{1-t})^2}
 \ge 1-\frac t2-\frac{7t^2}{50}.
\]
The sums of $2^{-j}$, $2^{-3j}$ and $2^{-5j}$ over $j\ge2$ are
$1/2$, $1/56$ and $1/992$, respectively. Hence these layers
contribute at least
\begin{equation}\label{eq:tail}
 \copyeq{u Q(u^2), Q(v) = 1/2 - v/96 - 21v^2/100000}
 {uQ(u^2),\qquad Q(v)=\frac12-\frac{v}{96}
                       -\frac{21v^2}{100000}.}
\end{equation}
Here $7\,\E W^2/(50\cdot992)<21/100000$.

For a positive integer $m$ put
\[
 \copyeq{D_m = 3*4^m, M = 4 D_m^2/3, T_m = set of all 1 + 3 sum_(j=0 to m-1) 4^j a_j for a_j = 0 or 1}
 {D_m=3\cdot4^m,\qquad M=\frac{4D_m^2}{3},\qquad
 T_m=\left\{1+3\sum_{j=0}^{m-1}4^j a_j:a_j\in\{0,1\}\right\}.}
\]
The possible upper endpoints of $C_k$ after fixing $m$ digits are
the numbers $a/D_m$, $a\in T_m$. The term $1$ in $T_m$ accounts
for an all-ones continuation. Denote by $\mathcal A$ the multiset
of $(D_m+a)^2+4b^2$ for $(a,b)\in T_m^2$. Thus $W$ is bounded
above on each cylinder by $w/M$ for the corresponding $w\in\mathcal A$.
The first two layers have the same conditional law of $W$. With
$N=4^m$ the resulting lower bound for \eqref{eq:radial} is
\begin{equation}\label{eq:G}
 \copyeq{G_m(u) = u Q(u^2) + (u/N) sum_(w in A) (sqrt((1-u^2 w/M)_+) + sqrt(4-u^2 w/M)/4)}
 {G_m(u)=u Q(u^2)+\frac{u}{N}\sum_{w\in\mathcal A}
   \left(\sqrt{(1-u^2w/M)_+}+\frac14\sqrt{4-u^2w/M}\right).}
\end{equation}
For layer one we used $\tfrac12\sqrt{1-t/4}=\tfrac14\sqrt{4-t}$
with $t=u^2w/M$.

For $\beta>0$ the second derivative of $u\sqrt{1-\beta u^2}$
is $-\beta u(3-2\beta u^2)/(1-\beta u^2)^{3/2}$ while the root is
positive. The second radical in \eqref{eq:G} stays positive because
$u^2w/M\le20/9$. Past its zero the first term with a truncated
radical vanishes. Also $uQ(u^2)$ is concave. Thus $G_m$ is
concave between consecutive breakpoints, including their endpoints
by continuity. It suffices to evaluate $u=\sqrt{M/b}$ for
\[
 b\in\mathcal B=\operatorname{supp}(\mathcal A)\cup\{3M,3M/4\}.
\]
All these values lie in the prescribed interval. Repeated values
are removed only from the list of breakpoints.

\subsection{An integer certificate}\label{sec:cert}

Set $k=10^6$. For $b\in\mathcal B$ define
\[
 \copyeq{U_b = floor(k sqrt(M/b)), L_b(t) = floor(k sqrt(M t_+)/b)}
 {U_b=\left\lfloor k\sqrt{M/b}\right\rfloor,\qquad
 L_b(t)=\left\lfloor\frac{k\sqrt{M t_+}}{b}\right\rfloor.}
\]
At $u=\sqrt{M/b}$, substitution in \eqref{eq:G} gives
\begin{equation}\label{eq:cert}
 \copyeq{Z_b = floor(Q(M/b) U_b + (1/(4N)) sum_(w in A) (4 L_b(b-w)+L_b(4b-w))) <= k G_m(sqrt(M/b))}
 {Z_b:=\left\lfloor Q(M/b)U_b+\frac1{4N}\sum_{w\in\mathcal A}
       \big(4L_b(b-w)+L_b(4b-w)\big)\right\rfloor
 \le kG_m\big(\sqrt{M/b}\big).}
\end{equation}
Since $Q$ is positive on $[1/3,4/3]$, rounding down preserves the
lower bound. Thus $\min_{b\in\mathcal B} Z_b/k$ bounds $G_m$ from
below on the entire interval.

\begin{table}[ht]
\centering
\caption{Lower bounds for all radii. The sum ranges over distinct
breakpoints, including the two endpoints.}\label{tab:certificate}
\smallskip
\begin{tabular}{rrrrrr}
\toprule
$m$ & $M$ & $|\mathcal B|$ & minimizing $b$ & $\min Z_b$ & $\sum Z_b$\\
\midrule
3 & 49152    & 66   & 38273   & 1004695 & 69264502\\
5 & 12582912 & 1024 & 9689408 & 1007957 & 1079433261\\
\bottomrule
\end{tabular}
\end{table}

\noindent\begin{minipage}{\linewidth}
The code below reproduces Table~\ref{tab:certificate}. A separate
implementation is in \texttt{density.py}. For \texttt{isqrt} we use
$\lfloor\sqrt{\lfloor t\rfloor}\rfloor=\lfloor\sqrt t\rfloor$ for
$t\ge0$, and for integral $b>0$ we use
$\lfloor\lfloor t\rfloor/b\rfloor=\lfloor t/b\rfloor$.
\small
\begin{verbatim}
from fractions import Fraction as F
from math import isqrt
for m in (3, 5):
    D, k = 3*4**m, 10**6
    M, T = 4*D**2//3, [1]
    for j in range(m):
        T += [t + 3*4**j for t in T]
    A = [(D+a)**2 + 4*b*b for a in T for b in T]
    Z = []
    for b in sorted(set(A) | {3*M, 3*M//4}):
        v = F(M, b)
        Q = F(1, 2) - v/96 - F(21, 100000)*v*v
        U = isqrt(k*k*M//b)
        def L(t):
            return isqrt(k*k*M*max(0, t))//b
        V = sum(4*L(b-w) + L(4*b-w) for w in A)
        Z.append(((Q*U + F(V, 4*len(A)))//1, b))
    print(len(Z), min(Z), sum(t for t,b in Z))
\end{verbatim}
\end{minipage}\par\medskip
\noindent The first row already gives lower density greater than $51/100$.
The second proves $G_5(u)\ge1007957/10^6$ throughout the scale
interval. This is the second bound in \eqref{eq:targets} and
completes the proof of Theorem~\ref{th:euclidean}.

\subsection{A shorter certificate for strict excess}\label{sec:short}

The qualitative counterexample does not require the full table.
For $j\ge1$, the weaker bound $t\le5/9$ in the square-root
identity above gives $\sqrt{1-t}\ge 1-t/2-9t^2/50$. Summing from
$j=1$ and using the same moments bounds these layers below by
$uQ_1(u^2)$, where $Q_1(v)=1-v/12-83v^2/10^4$. Thus only layer zero
requires subdivision. Retain three digits of
$C_1$ and two of $C_2$. In units of $1/192$ their respective upper
endpoints are
\[
 (1,4,13,16,49,52,61,64),\qquad (4,16,52,64).
\]
For each of the $32$ pairs $(a,b)$ round the upper bound
$((192+a)^2+4b^2)/49152$ upwards to the first available value $d/k$
in Table~\ref{tab:short} with positive multiplicity, $k=10^4$.
The second column gives the resulting counts $n_d$.
Concavity between breakpoints applies as before. At $u=\sqrt{k/d}$,
the lower bound times $k$ is at least $U_d+V_d/32$, where
\[
 \copyeq{U_d = floor(k sqrt(k/d) Q_1(k/d)), V_d = sum_(a<d) n_a floor(sqrt(k^3(d-a))/d)}
 {U_d=\left\lfloor k\sqrt{k/d}\, Q_1(k/d)\right\rfloor,\qquad
 V_d=\sum_{a<d} n_a
       \left\lfloor\frac{\sqrt{k^3(d-a)}}{d}\right\rfloor.}
\]
Here $(9/50)\E W^2/31=83/10^4$. Each floor can be checked by squaring.
For example $V_{7829}=\lfloor\sqrt{10^{12}\cdot237}/7829\rfloor=1966$.
All rows give at least $10003$. This proves strict excess over
$1/2$ even with the relaxed diameter bound $\tau(K)\le2R^2$. With
\eqref{eq:goal} it gives lower density greater than $0.508$.

\begin{table}[ht]
 \centering
 \caption{A short certificate. Multiplicity zero denotes an endpoint
 of the scale interval.}\label{tab:short}
 \smallskip
 \begin{tabular}{rrrrr}
 \toprule
 $d$ & $n_d$ & $U_d$ & $V_d$ & $U_d+\lfloor V_d/32\rfloor$\\
 \midrule
 7500 & 0 & 10093 & 0 & 10093\\
 7592 & 1 & 10051 & 0 & 10051\\
 7829 & 2 & 9945 & 1966 & 10006\\
 8025 & 1 & 9859 & 6080 & 10049\\
 8564 & 1 & 9632 & 12680 & 10028\\
 9011 & 3 & 9452 & 17640 & 10003\\
 10017 & 2 & 9077 & 32012 & 10077\\
 11150 & 4 & 8699 & 43735 & 10065\\
 12321 & 6 & 8350 & 59657 & 10214\\
 14314 & 6 & 7837 & 86657 & 10545\\
 16667 & 6 & 7335 & 112517 & 10851\\
 30000 & 0 & 5607 & 141675 & 10034\\
 \bottomrule
 \end{tabular}
\end{table}

\section{Length, packing and gaps}\label{sec:prelim}

We turn to dimension one. For a finite metric space $F$ write
\begin{equation}\label{eq:cut}
 \copyeq{d(x,y) <= sum_(A subset F) a_A abs(1_A(x)-1_A(y)) <= gamma d(x,y), a_A >= 0}
 {d(x,y)\le \sum_{A\subset F}a_A|\ind_A(x)-\ind_A(y)|
 \le \gamma d(x,y),\qquad a_A\ge0 .}
\end{equation}
For any metric space $Y$, let $c_1(Y)$ be the infimum of the
$\gamma\ge1$ for which \eqref{eq:cut} holds on every finite $F\subset Y$,
with the weights allowed to depend on $F$. An empty infimum is infinity.
This is the supremum of the finite $L^1$ distortions. The sum is an
$\ell_1$ distance, and conversely integrating level cuts of finitely
many real integrable functions gives such a sum. To prove
Theorem~\ref{th:cut} we keep every ball and every length in the
original metric. Only the cost of a cover changes. We first find a
compact part where small balls are heavy and arbitrary small sets
have controlled length. We then construct a cost from the cuts in
Section~\ref{sec:cuts}. Merging pieces of a nearly minimal cover
will force two disjoint balls, up to a small loss of mass, into a
set too short to contain them.

\subsection{Two density facts}

Let $F$ be a Borel subset of finite length in a complete separable
metric space. For $w=D$, or for a monotone cost $w$ on a compact $F$
which is continuous in Hausdorff distance on nonempty compacta and
satisfies $D\le w\le C D$, write
\[
 \copyeq{nu_h(A) = inf of sum_j w(V_j) over covers of A by V_j in F with D(V_j)<h, nu(A) = lim_(h->0+) nu_h(A)}
 {\nu_h(A)=\inf\left\{\sum_j w(V_j):A\subset\bigcup_j V_j,\quad
                    V_j\subset F,\quad D(V_j)<h\right\},\qquad
 \nu(A)=\lim_{h\downarrow0}\nu_h(A).}
\]
We use countable covers and evaluate costs on relative closures,
with $w(\varnothing)=0$. The outer measure $\nu$ is additive on
positively separated sets, hence is Borel on $F$, and
$\HH^1\le\nu\le C\HH^1$ there. For $w=D$ this is length.

\begin{lemma}\label{lem:local}
For $\HH^1$-almost every $x\in F$, for each $\eta>0$, every Borel
$V\subset F$ containing $x$ of sufficiently small diameter satisfies
\begin{equation}\label{eq:near}
 \nu(V)\le(1+\eta)w(V).
\end{equation}
For any compact $K\subset F$, at almost every $x\in K$ one has
\begin{equation}\label{eq:lost}
 \HH^1((F\setminus K)\cap B(x,t))=o(t)\qquad(t\downarrow0).
\end{equation}
\end{lemma}

\begin{proof}
Fix $\eta$ and let $U_h$ be the union of the violations of
\eqref{eq:near} of diameter less than $h$. A strict violation persists
on a sufficiently small relative open thickening, by continuity of
the cost on closures, or directly for diameter. Thus $U_h$ is relatively
open. Enclose each violating set $V$ in a ball of radius $2D(V)$
centred in $V$. Diameters are positive. Choose countably many disjoint
balls whose fivefold enlargements cover the union. One may choose
maximal disjoint subfamilies in decreasing dyadic size classes, each
time avoiding all previously chosen balls. Each unchosen ball meets
a chosen ball of at least half its radius. Write $V_i$ for the sets
associated to the chosen balls. Using them in a cover of $F$, and
covering their complement at cost arbitrarily close to its $\nu_h$,
gives
\[
 \eta\sum_i D(V_i)\le \nu(F)-\nu_h(F).
\]
Indeed the $V_i$ are disjoint and $\nu_h\le\nu$. The diameter content of
$U_h$ at scale $20h$ is at most $20\sum_i D(V_i)$. Taking the limit
shows that $\bigcap_{h>0}U_h$ has length zero. Since $F$ has finite
length, $\HH^1(U_h)\to0$. Use a countable sequence of $\eta$'s.

For \eqref{eq:lost} select disjoint balls of radii $t<h$ centred on
$K$ where the lost length exceeds $\eta t$. The sum of their radii
is bounded by $\HH^1((F\setminus K)\cap N_h(K))/\eta$, where $N_h$
denotes the closed $h$-neighbourhood. This tends to zero. The same
covering argument proves the assertion.
\end{proof}

\subsection{A compact part with uniform estimates}

Assume the conclusion of Theorem~\ref{th:cut} fails on a positive
length part of $P$. By Lemma~\ref{lem:local} with $w=D$ on $E$ the
upper density is at most one almost everywhere. The local distortion
is the infimum of $c_1(P\cap U)$ over basic open neighbourhoods $U$
of a point, and the lower density can be computed using rational radii.
Thus we can choose constants $1\le\gamma<\lambda<2$, a basic open $U$
with $c_1(P\cap U)<\gamma$ and a positive length compact set
$F\subset P\cap U$ on which $2\den^1(E,x)>\lambda$. Here and below
we use inner regularity of finite Borel measures on complete separable
metric spaces.

Choose constants
\begin{equation}\label{eq:constants}
 \frac1\lambda<b<\frac1\gamma,\qquad
 \kappa=1-\gamma b,\qquad q=\kappa/4,\qquad
 0<\zeta<(\lambda b-1)/3 .
\end{equation}
Write $\mu=\HH^1|_F$. By \eqref{eq:lost} the restriction to $F$
does not change the density at almost every point of $F$. Applying
\eqref{eq:near} on $F$ with $w=D$, we find a positive length compact
$K_0\subset F$ and $r_0>0$ with $D(K_0)<r_0/10$ such that
\begin{align}
 \mu(B(x,t))&\ge\lambda t
     &&(x\in K_0,\ 0<t<r_0),\label{eq:lowerF}\\
 \mu(V)&\le(1+\zeta)D(V)
     &&(V\subset F\ \text{Borel},\ V\cap K_0\ne\varnothing,\ D(V)<r_0).
     \label{eq:upperF}
\end{align}
Indeed, impose the first bound at rational radii below a common
cutoff, remove $U_h$ for the second bound, and restrict to a small
ball of positive remaining mass before taking a compact subset.
Approximation from below gives the bound at every radius.

For a finite $t$-separated set $A\subset K_0$ we have
\begin{equation}\label{eq:packing}
 \# A\le 4+4D(A)/t .
\end{equation}
For at least two points use the disjoint open balls of radius $t/2$.
Their union in $F$ has diameter at most $D(A)+t$, and
$\lambda>1+\zeta$. Notice that \eqref{eq:lowerF} counts mass in $F$,
which can be larger than the mass remaining in $K_0$.

\subsection{Small gaps with little exterior mass}

We need a version of the gap selection in Wang and Zhao
\cite[Lemma~3.9]{WZ}. The following proof uses the path metric on
a finite graph. An $s$-component is an equivalence class under finite
chains with successive distances strictly less than $s$.

\begin{lemma}\label{lem:gap}
Let $K\subset K_0$ be compact with $\mu(K)>0$, let
$\eta=\mu|_{F\setminus K}$ and fix $R>2$. There are partitions
$K=K^0_j\sqcup K^1_j$ into nonempty compact sets, with closest pairs
$a_j\in K^0_j$, $b_j\in K^1_j$, such that, writing
$g_j=d(a_j,b_j)$,
\begin{equation}\label{eq:gap}
 g_j\longrightarrow0,\qquad
 \eta(B(a_j,(R+1)g_j))=o(g_j).
\end{equation}
\end{lemma}

\begin{proof}
We first show that on every compact $T\subset K$ of diameter $L>0$
there is a finite-valued $1$-Lipschitz function of oscillation at least
$L/2$. Fix diametrical points $x,y$. The $s$-components of $T$ are
clopen, separated by at least $s$ and finite in number. Join every two
by an edge weighted by their minimum distance. Distance in this graph
from the component of $x$, pulled back to $T$, is $1$-Lipschitz. Its
value at $y$ is at most $L$. In fact that value tends to $L$.

To see this, lift a simple shortest path to a sequence in $T$ from $x$
to $y$. Realize the edges by closest pairs, and within each component
join entry to exit by an $s$-chain with the fewest possible edges.
The even vertices in each such chain are $s$-separated, as are the odd
ones. Different chains lie in different components. By
\eqref{eq:packing} there are at most $8+8L/s$ such vertices in all.
Parametrize the sequence by cumulative distance, omitting repeated
consecutive vertices. This gives a $1$-Lipschitz map on a finite set of
times in $[0,17L]$, since the total time is bounded by
$L+s(8+8L/s)$ for $s<L$.

If the total cost of the graph edges stays below $L-\xi$ for some
$\xi>0$ along a sequence $s\downarrow0$, take a Hausdorff limit of
these compact graphs of maps. It is the graph of a $1$-Lipschitz map
$f$ into $T$ on a compact time set $I$, with endpoints mapping to $x$
and $y$. The gaps in $I$ between its endpoints have total length at
most $L-\xi$. Indeed, shrink any finite collection of gaps slightly at
both ends. Each shrunken interval is eventually inside a jump, which
must be a graph edge since the other steps are shorter than $s$.
Distinct intervals lie in distinct jumps because a limiting time lies
between them. Letting the shrinkage tend to zero proves the bound.
Interpolate $d(x,f(\cdot))$ linearly across the gaps. Its range contains
$[0,L]$ while the gaps account for length at most $L-\xi$. Thus
$\HH^1(f(I))\ge\xi$, contrary to pure unrectifiability. This proves
the assertion about the oscillation.

If \eqref{eq:gap} fails, some $\beta,h_0>0$ give
$\eta(B(a,(R+1)g))\ge\beta g$ for every oriented closest pair across
a partition as above with gap $g<h_0$. Take $0<h<h_0$ and let $T$ be
an $h$-component of $K$ of positive diameter. Let $u$ be the function
just constructed on $T$. For each level between its extremes outside
its finite range, separate the lower level set in $T$ from the rest of
$K$. A chain crosses the level with a step shorter than $h$. Hence the
closest pair across the partition belongs to $T$, and the level lies
within $g<h$ of $u(a)$ for its first endpoint $a$.

Select disjoint balls $B(a_i,(R+1)g_i)$ as in
Lemma~\ref{lem:local}. For each original ball we can take an intersecting
selected one with $g_i\ge g/2$. The level then lies within
$5(R+1)g_i$ of $u(a_i)$. Consequently
\[
 \frac{D(T)}2\le 10(R+1)\sum_i g_i
        \le\frac{10(R+1)}{\beta}\eta(N_{(R+1)h}(T)).
\]
At any point the number of these neighbourhoods of different
components is bounded in terms of $R$ by \eqref{eq:packing}, applied
to one point from each component within $(R+1)h$ of the point.
Summing and using \eqref{eq:upperF}, we obtain
$\mu(K)\le C(R,\beta)\eta(N_{(R+1)h}(K))\to0$, a contradiction.
\end{proof}

\section{Finite samples of cuts}\label{sec:cuts}

A cut contributes its weight to the width of a set if it takes both
values there. Even under \eqref{eq:packing} the total width in a given
representation need not be finite. On the boundary of a binary tree
give each level-$j$ edge its own coordinate of weight $2^{-j}$,
$j\ge1$, and represent each ray by its edges. The distance in $\ell_1$
of distinct rays with $n$ common initial edges is $2^{1-n}$. Counting
prefixes at the separation scale gives \eqref{eq:packing}, yet the
coordinate widths sum to one at each level. We will measure the
width seen by a bounded number of points at a time.

\subsection{Moving samples to a common set}

For every nonempty finite $T\subset K_0$ we can choose numbers $v(T)$
so that on each finite $F'\subset K_0$ a single set of weights in
\eqref{eq:cut} realizes, simultaneously for all nonempty $T\subset F'$,
\[
 v(T)=\sum_{A\subset F'}a_A\osc_T\ind_A.
\]
Indeed every cut meeting both colours on $T$ separates an edge of
any tree spanning $T$. Thus $v(T)$ is at most $\gamma$ times the
length of such a tree. In the product of these compact intervals for
all $T$, the constraints for each $F'$ are closed, since the sum of
the nontrivial weights on $F'$ is bounded by the same tree argument.
They have the finite intersection property by using weights on the
union and restricting cuts. Compactness proves the claim. Comparing
two tuples on their union gives
\[
 |v(\{x_1,\ldots,x_m\})-v(\{y_1,\ldots,y_m\})|
 \le\gamma\sum_{j=1}^m d(x_j,y_j).
\]
We allow repetitions. For $m\ge2$ and nonempty compact $A\subset K_0$ put
\[
 w_m(A)=\max_{x_1,\ldots,x_m\in A}v(\{x_1,\ldots,x_m\}),
 \qquad w_m(\varnothing)=0.
\]
On nonempty compacta $w_m$ is $\gamma m$-Lipschitz in Hausdorff distance.

Following the choice of indices in \cite[Lemma~3.1]{WZ}, we single out
one terminal set. The key point in the next estimate is the sample
size $m$ at that set, even when many paths end there.

\begin{lemma}\label{lem:two}
Let $A_0,\ldots,A_n$ be nonempty compact subsets of $K_0$, $n\ge1$.
For $1\le i\le n$ choose diametrical points $p_i,q_i$ of $A_i$ and
points $p_i'\in A_{\alpha_i}$, $q_i'\in A_{\beta_i}$, with
$\alpha_i,\beta_i\ne i$. Write $e_i=d(p_i,p_i')+d(q_i,q_i')$.
There exist $\varnothing\ne S\subset\{1,\ldots,n\}$ and
$z\in\{0,\ldots,n\}\setminus S$, depending only on the destinations,
such that for $I=S\cup\{z\}$ and every $m\ge2$,
\begin{equation}\label{eq:two-exit}
 \copyeq{w_m(union_(i in I) A_i) <= w_m(A_z) + sum_(i in S) (w_(m+2)(A_i) - (D(A_i)-gamma e_i)/2)}
 {w_m\left(\bigcup_{i\in I}A_i\right)
 \le w_m(A_z)+\sum_{i\in S}
 \left(w_{m+2}(A_i)-\frac{D(A_i)-\gamma e_i}{2}\right).}
\end{equation}
\end{lemma}

\begin{proof}
\emph{Paths.}
Draw separate directed arcs from $i$ to $\alpha_i$ and $\beta_i$,
allowing parallel arcs. Let $\partial T$ consist of the destinations
outside $T$ of arcs from $T$. Choose a smallest nonempty
$S\subset\{1,\ldots,n\}$ with $|\partial S|\le1$. The full set is a
candidate. If $S$ is a singleton both arcs end at the same vertex $z$.
Otherwise $|\partial(S\setminus\{i\})|\ge2$ for every $i\in S$.
The only possible new destination outside $S\setminus\{i\}$ is
$i$. Hence $\partial S=\{z\}$, and for every $i\in S$ an arc to
$z$ starts in $S\setminus\{i\}$. In particular at least two arcs
enter $z$.

From each $i\in S$ there are two simple paths to $z$ in $I$ sharing
neither internal vertices nor arcs. Indeed, if removal of one internal
vertex disconnects $i$ from $z$, the reachable set is a proper nonempty
subset of $S$ with at most one outside destination. The same holds
upon removal of one arc, since if all of $S$ is still reachable, at
least one arc into $z$ remains. Split each internal vertex into an
entrance and an exit joined by a unit-capacity arc, and give each
original arc capacity one. An initial path exists, since otherwise the reachable vertices
would have no outgoing arc. A cut of capacity one in the split
network would remove precisely one internal vertex or one original
arc, both possibilities just excluded.
After sending one unit along a path, failure to find an augmenting path
would give such a cut by taking the reachable set in the residual
network. Augmentation and deletion of cycles give the two paths.
There is no disjointness requirement between different sources.

\emph{Samples.}
Assign each of $m$ samples $U$ from the union to one set containing it.
For each sample outside the terminal set in this assignment, choose
independently and uniformly one of the two paths from its index.
Move it along the path, using the indicated exit and arrival points
on each arc. Retain only the final arrivals and the stationary samples
at $z$, obtaining an $m$-tuple $Y$ in $A_z$. Before making any choices
form $T_i\subset A_i$, $i\in S$, from
\begin{itemize}
 \item the samples assigned to $i$,
 \item the arrival points at $i$ along both possible paths of each sample,
 \item $p_i,q_i$.
\end{itemize}
A sample starting at $i$ never returns. Each other sample can visit $i$
on at most one of its two paths. Therefore $|T_i|\le m+2$.

\emph{A single cut.}
Write $o(T)$ for the oscillation of its indicator on $T$ and $[x,y]$
for the indicator of a separation. We claim
\begin{equation}\label{eq:colour}
 \copyeq{o(U) - E o(Y) <= sum_(i in S) (o(T_i) - [p_i,q_i]/2 + ([p_i,p_i']+[q_i,q_i'])/2)}
 {o(U)-\E o(Y)\le
 \sum_{i\in S}\left(o(T_i)-\tfrac12[p_i,q_i]
          +\tfrac12([p_i,p_i']+[q_i,q_i'])\right).}
\end{equation}
The right side is a nonnegative half-integer. If it is at least one
there is nothing to prove. If zero, each sample keeps its colour. If
it is $1/2$, either exactly one arc changes colour and all $T_i$ are
monochromatic, or there is one bichromatic $T_i$ with opposite exit
colours and no arc changes colour. In the first case each sample can
use the exceptional arc on at most one path. In the second, each
sample from elsewhere can pass through $i$ on at most one path,
and a sample starting at $i$ agrees with exactly one of its exits.
Thus each sample changes colour with probability at most $1/2$.
For two initially opposite samples with change probabilities $s,t$,
independence gives probability
\[
 (1-s)(1-t)+st=\tfrac12+\tfrac12(1-2s)(1-2t)\ge\tfrac12
\]
of opposite final colours. This proves \eqref{eq:colour}.
Use common cut weights on all possible sample and path points and sum.
Now $\E v(Y)\le w_m(A_z)$, while \eqref{eq:cut} bounds the subtracted
distance from below and the two added distances from above. Maximizing
over $U$ gives \eqref{eq:two-exit}.
\end{proof}

\subsection{A width comparable to diameter}

For $m\ge2$ we have
\[
 D(A)\le w_m(A)\le C_m D(A),\qquad
 C_m=20\gamma(1+\lceil\log_2 m\rceil).
\]
The lower bound follows by sampling a diameter. For the upper bound,
start with one sample point and enlarge the net successively to maximal
$2^{-j}D(A)$-separated subsets of the sample, $j\ge1$. Assume $D(A)>0$.
Joining new points to the previous net gives a spanning tree of length
at most
\[
 D(A)\sum_{j\ge1}2^{1-j}\min\{m,4+4\cdot2^j\}
 \le 20(1+\lceil\log_2m\rceil)D(A)
\]
by \eqref{eq:packing}, splitting the sum at $\lceil\log_2m\rceil$.
Fix $M$ with $2C_{M+2}/(M-1)\le\kappa/4$ and set
\begin{equation}\label{eq:width}
 W(A)=\frac1{M-1}\sum_{m=2}^M w_m(A),\qquad C=C_M .
\end{equation}
This monotone continuous cost satisfies $D\le W\le CD$.

If $e_i\le bD(A_i)$ for all $i\ne0$, averaging \eqref{eq:two-exit}
gives the following replacement for the Gaussian width estimate of
\cite[Proposition~3.3]{WZ}:
\begin{equation}\label{eq:gain}
 \copyeq{W(union_(i in I) A_i) <= sum_(i in I) W(A_i) - q sum_(i in I except z) D(A_i)}
 {W\left(\bigcup_{i\in I}A_i\right)\le
       \sum_{i\in I}W(A_i)-q\sum_{i\in I\setminus\{z\}}D(A_i).}
\end{equation}
Indeed, in the sum of $w_{m+2}-w_m$ only two positive end terms remain.
Their average cost is at most $\kappa D(A_i)/4$ against a saving of
$\kappa D(A_i)/2$ at each nonterminal index. No error proportional to
$D(A_z)$ occurs.

\subsection{Merging a finite cover}

Suppose compact $X\subset K_0$ is covered by nonempty compact subsets
$A_0,\ldots,A_n$ of $X$. Mark index zero and require $D(A_i)>0$ for
$i\ne0$. Start with singleton groups of indices. Write
\[
 B_J=\bigcup_{i\in J} A_i,\qquad
 E_J=\sum_{i\in J}W(A_i)-W(B_J)
\]
for a current group $J$, and $U_J$ for the union of the other groups'
sets. While at least two groups remain, try to choose, in each group
not containing zero, a diameter pair whose distances to $U_J$ sum to
at most $bD(B_J)$. If successful, take closest points as destinations
and merge the groups given by \eqref{eq:gain}, treating the group of
zero as marked. At each stage
\begin{equation}\label{eq:budget}
 E_J\ge0,\qquad W(B_J)\le\max_{i\in J} W(A_i)+(C/q)E_J.
\end{equation}
This holds initially. In a merger the new loss $E_J$ exceeds or equals
the sum of the old losses plus $q$ times the sum of the nonterminal
diameters. The new width exceeds the terminal width by at most $C$
times that sum of diameters. Apply induction to the terminal group.

The number of groups decreases. Either one group remains or some
unmarked group satisfies, for every diametrical pair $p,p'$ of $B_J$,
\begin{equation}\label{eq:exit}
 \dist(p,U_J)+\dist(p',U_J)>bD(B_J).
\end{equation}
All estimates are independent of the number of mergers.

\section{The local distortion bound}\label{sec:close}

\begin{proof}[Proof of Theorem~\ref{th:cut}]
Continue with the compact part $K_0$ selected in Section~\ref{sec:prelim}
and the cost $W$ of \eqref{eq:width}. We give the details of the
localization, following the thin shell and cover arguments of
\cite[Lemmas~3.10 and~3.11]{WZ}. It is essential to control the mass of
$F$ outside the part where the cost estimates are uniform.

Let $\nu$ be the measure defined by $W$ on $K_0$. For a positive length
compact subset $K\subset K_0$ we may arrange that for all compact
$V\subset K$,
\begin{equation}\label{eq:uniform}
 \nu(V)\le (1+\eps(h))W(V)\quad(D(V)\le h),\qquad
 \eps(h)\longrightarrow0 .
\end{equation}
Indeed for error $1/j$, $j\ge1$, remove a relatively open exceptional
set as in Lemma~\ref{lem:local} of length less than
$2^{-j-1}\mu(K_0)$. Keep the support of the restricted length on the
remaining compact set. Thus $K$ has no isolated points. Choose $R>2$
large, then $0<\rho<1/2$ small, so that
\begin{equation}\label{eq:shell-choice}
 \lambda(R-2)>(1+\zeta)(1+\rho)(R+1),
 \qquad 4C(1+C/q)\rho<1.
\end{equation}
Write $\eta=\mu|_{F\setminus K}$. Take the partitions of
Lemma~\ref{lem:gap}, suppress the index $j$,
and write $g=g_j$, $a=a_j$. All small error estimates below are as
$j\to\infty$.

\emph{A thin shell.}
For some $2g\le r\le Rg$ and some $\sigma\in\{0,1\}$ we have
\begin{equation}\label{eq:shell}
 D\{x\in K^\sigma:|d(a,x)-r|<\rho^2g\}\le 2\rho g .
\end{equation}
Otherwise for every $r$ there would be four points, two on each side,
all pairwise distances larger than $2\rho g$. Indeed, distances across
the partition are at least $g$. The four disjoint balls of radius
$\rho g$ lie in the shell of half-thickness $\rho(1+\rho)g$ and have
total $\mu$-mass at least $4\lambda\rho g$. Integrating the shell mass
over $r$ and using \eqref{eq:upperF} yields
\[
 4\lambda\rho(R-2)g^2
 \le 2\rho(1+\rho)g\,\mu(B(a,(R+1)g))
 \le 4\rho(1+\rho)(1+\zeta)(R+1)g^2,
\]
contradicting \eqref{eq:shell-choice}.

Let $X=\overline{K^\sigma\cap B(a,r)}$. As the closure of a relatively
open part of $K$, it has no isolated points. If $c$ is the closest-pair
endpoint on side $\sigma$, then $B(c,g)\cap K\subset X$. It follows
from \eqref{eq:lowerF}, \eqref{eq:gap} and \eqref{eq:upperF} that
\begin{equation}\label{eq:big}
 \mu(X)\ge\lambda g-o(g),\qquad D(X)>g
\end{equation}
for large $j$. Mark the closure in $X$ of the part where
$d(a,x)>r-\rho^2g$, using an arbitrary singleton of $X$ if this part
is empty. Call the marked set $A_0$. By \eqref{eq:shell} and the
definition of $X$,
\begin{equation}\label{eq:mark}
 D(A_0)\le 2\rho g,\qquad
 B(x,\rho^2g)\cap K\subset X\quad(x\in X\setminus A_0).
\end{equation}

\emph{Accounting for the missing mass.}
Cover $X$ by finitely many unmarked compact subsets $A_i$ of $X$ of
positive diameters less than $g^2$, with $\sum_{i\ge1} W(A_i)\le
\nu(X)+g^2$. To do so start with a countable cover at scale $g^2/2$
within $g^2/2$ of the infimum. Intersect with $X$, discard empty sets,
take closures and thicken slightly in $X$, keeping the sum of cost
increases below $g^2/2$ by continuity. Take a finite subcover by the
open thickenings and then their closures. Positive diameter follows
from the absence of isolated points. Denote the minimum of these
diameters by $d_*$.

At $x\in X\setminus A_0$ consider all $d_*\le t\le\rho^2g$ with
$\eta(B(x,t))>\zeta t$. If there are any, let $s_x$ be their
supremum. Uniformly $s_x=o(g)$ by \eqref{eq:gap}, and
$\eta(B(x,s_x))\ge\zeta s_x$ by monotonicity. Choose disjoint balls
from this family successively with radius at least half the supremum
still available. Compactness and $s_x\ge d_*$ ensure termination.
Each original centre $x$ lies within $3s$ of some selected centre $y$
with radius $s\ge s_x/2$.

Add $\overline{B(y,3s)\cap X}$ as an unmarked set for each selection.
Its diameter is at most $6s$ and strictly larger than $2s$. Indeed
$3s<\rho^2g$ for all large $j$. The radius $3s$ exceeds the
supremum $s_y$ of exceptional radii, so
$\eta(B(y,3s))\le3\zeta s$. By \eqref{eq:mark} this leaves mass at
least $3s(\lambda-\zeta)$ in $B(y,3s)\cap X$.
Use \eqref{eq:upperF} and $3(\lambda-\zeta)>2(1+\zeta)$.
In particular the minimum diameter has not decreased. The additional
cost is at most
\[
 6C\sum s\le(6C/\zeta)\eta(B(a,(R+1)g))=o(g).
\]

\emph{Two endpoint balls.}
Apply the merging procedure including the marked set. For any group
$J$ at any stage, $B_J$ and the initial unmarked sets outside $J$
still cover $X$. Hence
\[
 \copyeq{nu(X) <= (1+epsilon(2Rg)) (W(B_J)+sum_(i not in J, i!=0) W(A_i))}
 {\nu(X)\le(1+\eps(2Rg))
       \left(W(B_J)+\sum_{i\notin J,\ i\ne0}W(A_i)\right).}
\]
Since $\nu(X)\le C\mu(X)=O(g)$, the initial cost bound gives
\[
 E_J\le \ind_{\{0\in J\}}W(A_0)+o(g)
\]
uniformly in $J$. By \eqref{eq:budget} the marked group's width is
at most $2C(1+C/q)\rho g+o(g)<g$, and the widths of all other groups
are $o(g)$. By \eqref{eq:big} one group cannot suffice.

Let $Y$ be an unmarked final group set satisfying \eqref{eq:exit}
and $U$ the union of the others. Write $d_0=D(Y)$, so
$d_*\le d_0<\rho^2g$. For $x\in Y\setminus U$ we have $x\notin A_0$
and
\[
 \eta(B(x,d_0))\le\zeta d_0 .
\]
Otherwise $s_x\ge d_0$ and an added set containing $x$ has diameter
strictly larger than $2s\ge s_x\ge d_0$. It is too large to belong
to the group of $Y$ and would put $x$ in $U$ if it belonged to
another group.

Finally choose a diameter pair $p,p'$ of $Y$ and take
\[
 u=\min\{\dist(p,U),d_0\},\qquad
 v=\min\{\dist(p',U),d_0-u\}.
\]
By \eqref{eq:exit}, $bd_0<u+v\le d_0$. The two open balls of
radii $u,v$ at these points are disjoint, taking a ball of radius
zero to be empty. For each positive radius the centre lies outside
$U$, the ball misses $U$, and its intersection with $K$ lies in $X$
by \eqref{eq:mark}, hence in $Y$. Applying the last exterior-mass
estimate at the centres with positive radii gives
\[
 (1+\zeta)d_0\ge\mu(Y)\ge\lambda(u+v)-2\zeta d_0
      >(\lambda b-2\zeta)d_0>(1+\zeta)d_0 ,
\]
a contradiction. Both the radii and the mass in this last step are
measured in the original metric.
\end{proof}

\section{Spaces satisfying the strict half-density criterion}\label{sec:positive}

\begin{corollary}\label{cor:lp}
Let $E$ be Borel of finite length in a complete separable metric
space. If $\den^1(E,x)>1/2$ and
$\lim_{r\downarrow0}c_1(E\cap B(x,r))=1$ almost everywhere on $E$,
then $E$ is countably $1$-rectifiable. In particular the strict
half-density criterion holds in every real normed plane and in
separable real $L^p$ for $1\le p\le2$.
\end{corollary}

\begin{proof}
Maximize the length in $E$ covered by countably many Lipschitz images
of compact subsets of the line. A union of a maximizing sequence of
such covers attains the supremum. The Borel remainder $P$ is purely
unrectifiable, since one can restrict to bounded domains and extend to
their closures by completeness. Apply Theorem~\ref{th:cut} and use
monotonicity of $c_1$ to see that $P$ has length zero.

For a normed plane approximate its dual unit ball by centrally symmetric
polygons with centre zero. Each polygon is the Minkowski sum of
$[-v_j/2,v_j/2]$ over one edge vector from each opposite pair.
Indeed the cyclic lists of edge vectors agree after combining parallel
edges, and the centres agree. The support functions
$\frac12\sum_j|\langle v_j,\cdot\rangle|$ approximate the norm
uniformly on the unit circle. Rescaling gives $c_1=1$.

For $p=1$ use the cut representation. For $p=2$ project the finite
span of the points onto a standard Gaussian vector and take the
expected absolute value. We recall the stable law argument for
$1<p<2$ (see \cite{BDK}). Simple function approximation on a common
finite partition reduces any finite list of distances to $\ell_p^n$,
with the measures of the cells absorbed into the coordinates. Put
$I_s=\int_0^\infty(1-\cos t)t^{-1-s}\,\dd t\in(0,\infty)$ for $0<s<2$.
In each coordinate independently take a Poisson process of intensity
$t^{-1-p}\,\dd t/I_p$ on $[1/N,N]$ and sum its points with independent
fair signs to obtain a vector $Z_N$. Summing the Poisson series gives,
for $u>0$,
\[
 \copyeq{E cos(u<v,Z_N>) = exp(-sum_j integral_(1/N to N) (1-cos(uv_j t))/(I_p t^(1+p)) dt) decreases to exp(-u^p norm_p(v)^p)}
 {\E\cos(u\langle v,Z_N\rangle)=
 \exp\left(-\sum_j\int_{1/N}^N
       \frac{1-\cos(uv_j t)}{I_p t^{1+p}}\,\dd t\right)
 \downarrow \exp(-u^p\|v\|_p^p).}
\]
By the integral formula for $I_1$, Tonelli's theorem and monotone
convergence,
\[
 \E|\langle v,Z_N\rangle|
 \longrightarrow I_1^{-1}\int_0^\infty
       (1-e^{-u^p\|v\|_p^p})u^{-2}\,\dd u=c_p\|v\|_p.
\]
Here $0<c_p<\infty$ since $p>1$. Apply this simultaneously to all
differences of distinct points and rescale, proving $c_1=1$.
\end{proof}

\begin{example}[Equality in the taxicab plane]\label{ex:equal}
Bate's example \cite[Theorem~1.1]{Bate} has exact ball masses in an
infinite-dimensional space. For equality of the lower density in a
plane, take integers $b_k\ge2$ tending to infinity, $h_0=1$,
$h_k=(b_1\cdots b_k)^{-1}$, and in $\ell_1^2$ let
\[
 Q=\left\{\left(\sum_{k\ {\rm odd}} j_kh_k,
                  \sum_{k\ {\rm even}}j_kh_k\right):
                    0\le j_k<b_k,\quad j_k\in\mathbb Z\right\}.
\]
The compact set $Q$ is purely unrectifiable. Each coordinate projection
has length zero, since the level-$k$ intervals of length $h_k$ covering
it have total length at most the reciprocal of the product of the
omitted bases through level $k$. Use the area formula as in
Section~\ref{sec:product}, with equivalence of norms for null sets.

A cylinder of depth $k$ has diameter $h_k$, by summing the tail
$\sum_{i>k}(b_i-1)h_i=h_k$. The sum of the two coordinates maps it
$1$-Lipschitzly onto an interval of that length. Covering by deeper
cylinders proves that its length is exactly $h_k$. Distinct cylinders
at the same depth are disjoint since, at the first different digit,
the tail of that parity alone cannot cancel the difference. Thus
length on $Q$ is the uniform product probability.

Take $h_k\le r<h_{k-1}$, and write $r/h_k=m+u$ with $m\ge1$ integral,
$0\le u<1$. Fix a centre and keep its first $k-1$ digits. Order the
choices at digit $k$ by increasing difference from the centre digit.
The $(i+1)$st difference is at most $i$. The first $m$ cylinders lie
in the ball up to a null set, since the tail contributes at most
$h_k$, with equality only at coordinate extremes. In the next
cylinder order digit $k+1$ in the same way. The contribution after
digit $k$ is at most $(i+1)h_{k+1}$ for the $(i+1)$st choice. Thus
at least a fraction $\max(0,u-1/b_{k+1})$ of that cylinder is in the
open ball. The ball has length at least $r-h_{k+1}$. This gives
$\den^1(Q,x)\ge1/2$ everywhere and Theorem~\ref{th:cut} gives equality
almost everywhere.
\end{example}

\section{A metric on the half-line}\label{sec:half}

We next construct sets violating the strict criterion, even in smooth
finite-dimensional norms. Our starting point is the tent construction
of Wang and Zhao \cite[\S4]{WZ}. We vary the slopes and the spacing of
the tents, compute the exact gain on the half-line, and arrange that
the final metric can approach a planar metric. The parameters below
are independent of those in Sections~\ref{sec:prelim}--\ref{sec:positive}.

Take $0<h\le3/10$ and put
\begin{equation}\label{eq:para}
 \nu=1-h,\quad L=1/\nu,\quad k=\frac{h}{2-h},\quad
 0<\delta\le kh,\quad b=1+\delta\le3\nu/2,\quad a=1/b .
\end{equation}
For $T>0$ let $A(T)$ be the smallest power, with integer exponent,
of $(1+\nu-\delta)/(2\nu)>1$ which is at least $2\nu T$. Put
\begin{align}
 p(T)&=(1+\nu)T-A(T),\nonumber\\
 f_T(u)&=(aT-L|u-T|)_+-((1-a)T-L|u-p(T)|)_+ .
 \label{eq:tent}
\end{align}
Here $w_+=\max(0,w)$. The valley centre satisfies
$\delta T<p(T)\le hT$. The two half-widths sum to $\nu T$ and the
centres are at least $\nu T$ apart. The valley half-width
$\nu(1-a)T$ is less than $\delta T$. Thus $f_T$ vanishes on the
negative half-line, is $L$-Lipschitz on $\R$ and has oscillation $T$.
The heights in absolute value at the two centres are at most $a$ times
the respective abscissas, so $|f_T(u)|\le au$ for $u\ge0$.

On $[0,\infty)$ define
\[
 d_+(s,t)=\max\{a|s-t|,\ \sup_{T>0}|f_T(s)-f_T(t)|\}.
\]
It is a metric and
\begin{equation}\label{eq:plus}
 d_+(s,t)\le\min\{L|s-t|,\max(s,t)\}.
\end{equation}
For values of opposite sign the difference is at most
$T-L|u-T|\le u$ at the argument $u$ giving the positive value.

\begin{lemma}\label{lem:tent}
If $\varnothing\ne S\subset[0,T]$ and $\sup S=T>0$, then
$\osc_S f_T\ge |S|^*$, where $|\cdot|^*$ is Lebesgue outer length.
For $0\le s\le r$, $r>0$,
\begin{equation}\label{eq:halfline}
 Q(s,r)=\{0\le t\le br:d_+(s,t)\le r\},\qquad
 |Q(s,r)|\ge(1+k\delta)r .
\end{equation}
There are pairs with $0<s<\nu r$ for which even the full closed ball
in the half-line has length exactly $(1+k\delta)r$.
\end{lemma}

\begin{proof}
Take the closure of $S$ and let its length be $m$. If it lies on the
rising side of the positive tent, the slope $L$ suffices. Otherwise
the oscillation is at least $aT$. When $m>aT$, the distance from
$p(T)$ to the closure is at most $(T-m)/2$. Indeed a slightly larger
radius still gives an interval inside $[0,T]$ and its length exceeds
the length of the complement. Since $(T-m)/2<\nu(1-a)T$, this finds
a point in the valley and gives oscillation at least
$T-L(T-m)/2\ge m$.

By \eqref{eq:plus}, $[0,r]\subset Q(s,r)$. Suppose that $0<x<\delta r$
and $r+x$ is excluded. The straight coordinate cannot exclude it.
Nor can two values of the same sign, or a positive value at $s$ and
a negative value at $r+x$. Thus some $T$ gives
$f_T(s)<0<f_T(r+x)$ with
\[
 |x-(T-r)|+|A(T)+s-(1+\nu)T|<\nu(T-r).
\]
Writing $B=T-r$ and $Z=A(T)+s-(1+\nu)r$, we obtain $B>0$ and
\[
 x<Z,\quad Z-x<2\nu B,\quad 2B<x+Z<2(1+\nu)B .
\]
In particular $kZ<x<Z$. The distinct candidate values of $Z$ are
separated by at least $(h-\delta)r$, since $A(T)>2\nu r$. If there are
no exclusions the bound holds. Otherwise let $Z_0$ be the first positive
candidate among those with $T>r$. If $Z_0\ge\delta r$ the first
$k\delta r$ of the extra segment survives. If $Z_0<\delta r$, the first
forbidden interval has length at most $(1-k)Z_0$ and later intervals
start no earlier than $kZ_0+k(h-\delta)r$. From the interval
up to the smaller of this last point and $\delta r$, remove at most
$(1-k)Z_0$. The surviving length is therefore at least
\[
 \min\{\delta r-(1-k)Z_0,\ k(h-\delta)r-(1-2k)Z_0\}\ge k\delta r .
\]
The last inequality uses $\delta\le kh$ and $2k<1$.

Finally, for any $T>0$ take
$r=T/(1+\delta/(1+\nu))$ and $s=p(T)$. Then $0<s<\nu r$.
For $k\delta r<x<\delta r$ we have $|x-(T-r)|<\nu(T-r)$, so the
value at $r+x$ is positive and $f_T(r+x)-f_T(s)>r$.
If $t>br$ then $s\le hT\le(1-a\nu)t$, so
$f_t(s)\le0$ and $f_t(t)=at>r$. This proves equality.
\end{proof}

The largest gain $k\delta$ allowed by \eqref{eq:para} occurs at
\begin{equation}\label{eq:opt}
 \copyeq{h_* = (7-sqrt(41))/2, delta_* = (3 sqrt(41)-19)/4, (1+k_* delta_*)/2 = (125-17 sqrt(41))/32 = theta_0, k_* = h_*/(2-h_*)}
 {h_*=\frac{7-\sqrt{41}}2,\qquad
 \delta_*=\frac{3\sqrt{41}-19}4,\qquad
 \frac{1+k_*\delta_*}{2}=\frac{125-17\sqrt{41}}{32}=:\theta_0,
 \quad k_*=\frac{h_*}{2-h_*}.}
\end{equation}
Indeed $k\delta$ is bounded by the smaller of $k^2h$ and
$k(1-3h)/2$. Equating the bounds gives $h^2-7h+2=0$ with just
one admissible root. The first bound increases, and the second
decreases from $h_*$ to $3/10$ since its derivative has the sign
of $2-12h+3h^2$. The choice $h=3/10,\ \delta=1/20$ already gives
$1+k\delta=343/340$, compared with the factor $121/120$ in
\cite[Proposition~4.6]{WZ}. The equality in Lemma~\ref{lem:tent}
concerns the half-line construction alone.

\section{A compact metric with extra mass in small balls}\label{sec:fold}

\subsection{The dyadic construction}

Keep \eqref{eq:para}. Let $0<\eps<1$ and put
\begin{equation}\label{eq:bridge}
 c=\nu/b,\qquad v=\frac{\eps(1-c)}{64},\qquad
 G=\frac{v}{2(b-\nu)}=\frac{\eps}{128b}.
\end{equation}
For $i\ge0$ write $H_i=2^{-i}$ and let $\cD_i$ be the grid of mesh
$H_i$ on $[0,1]$, $C_i=\cD_i\setminus\cD_{i-1}$ for $i\ge1$,
$C_0=\{0,1\}$, and $D=[0,1]\setminus\bigcup_i\cD_i$. For $i\ge1$
and $e\in C_i$ define
\[
 P_i(u)=\max(u,cu+vH_i),\qquad
 H_i^*(e\pm u)=e\pm P_i(u)\quad(0<u\le H_i),\qquad H_i^*(e)=e.
\]
These definitions agree at the old grid points. The map preserves each
open grid interval of level $i$ and is nonexpanding there. It moves
points by at most $vH_i$ and is the identity at distance at least
$\eps H_i/64$ from $C_i$. Set $V_{i,e}(s)$ equal to $H_i^*(s)-e$
clipped to $[-H_i/8,H_i/8]$.

Write $B_0=1/2$, $B_i=H_i/4$ for $i\ge1$. Use the functions
\eqref{eq:tent} on the whole line and define
\begin{align*}
 \rho_i(s,t)&=\max\Big\{a|s-t|,\!
 \sup_{\substack{e\in C_i,\ \sigma=\pm1\\0<T\le B_i}}
 |f_T(\sigma(s-e))-f_T(\sigma(t-e))|\Big\},\\
 d_0&=\rho_0,\\
 d_i(s,t)&=\max\Big\{\rho_i(s,t),\ d_{i-1}(H_i^*(s),H_i^*(t)),\
                 \max_{e\in C_i}|V_{i,e}(s)-V_{i,e}(t)|\Big\}.
\end{align*}
These are metrics on $[0,1]$. Within each open level-$i$ interval,
$d_i\le L|s-t|$ by induction. Since each point and its moved position
are equal or in the same open level-$(i-1)$ interval, the recursive
term differs from $d_{i-1}(s,t)$ by at most $2LvH_i$. New oscillations
are at most $H_i/4$ and the straight coordinate is already present.
Summing the errors and taking the largest new oscillation gives uniform
convergence to $d_\infty$ and
\begin{equation}\label{eq:limit}
 d_j-2LvH_j\le d_\infty\le\max\{d_j,H_j/8\}+2LvH_j .
\end{equation}
In detail, the same two bounds hold for all later $d_i$, so the
uniform Cauchy criterion holds since $H_j\to0$.

Identify $D$ with the binary sequences representing its points.
For distinct $s,t\in D$ let $n\ge1$ be the first differing digit and
$\Delta=|s-t|$. Define, with zero values on the diagonal,
\begin{equation}\label{eq:R}
 R(s,t)=\sqrt{\Delta^2+G^2H_n^2},\qquad
 d(s,t)=\max\{d_\infty(s,t),aR(s,t)\}.
\end{equation}
Here $H_n$ is an ultrametric distance and $R$ is a metric by the
Euclidean triangle inequality. The extra term $aR$ will allow a planar
comparison. At level $n-1$ we have $d_{n-1}\le L\Delta$. At later
levels the tent terms are at most $L\Delta$ and the clipped terms at
most $\Delta+2vH_i$. Summing the recursive errors starting at $n$ gives
$d_\infty\le L(\Delta+4vH_n)$. In fact a clipped term at level
$i\ge n$ contributes at most $\Delta+2vH_i+2LvH_i$ after all
later errors. Since $4v=8(b-\nu)G$, Cauchy--Schwarz gives
\begin{equation}\label{eq:compR}
 aR\le d\le L\sqrt{1+64(b-\nu)^2}\,R .
\end{equation}
Since $\Delta\le2H_n$, the completion is the compact space
$\Sigma=\{0,1\}^{\N}$ with $d$ bi-Lipschitz equivalent to the
ultrametric. Both expansions of an interior dyadic rational are kept.
In \eqref{eq:R} on the completion we use the continuous extension from
$D$, without assigning a single grid value to both expansions.

\subsection{Length}

Covering by $2^n$ cylinders of depth $n$ gives finite length. The
space is purely $1$-unrectifiable. Indeed, for a Lipschitz map from a
compact subset of the line to an ultrametric space the image within
radius $r$ of a domain density point has diameter $o(r)$. The gaps
in that interval have total length $o(r)$, so any two domain points
there can be joined by finite chains of step $o(r)$, for instance by
taking a sufficiently fine finite net. The largest image step bounds
the distance of the endpoints. Select disjoint intervals with fivefold
enlargements covering the density points as in Lemma~\ref{lem:local},
requiring the enlarged intervals to have image diameters at most
$\eta$ times their radii. The sum of the radii is bounded on a bounded
domain. Let the scale and then $\eta$ tend to zero. The null part has
null image as well. This proves the assertion by completion of bounded
domains and bi-Lipschitz invariance.

For $A\subset\Sigma$, identifying $A\cap D$ with real numbers, we claim
\begin{equation}\label{eq:lower-length}
 \HH^1_d(A)\ge |A\cap D|^*/(1+\eps).
\end{equation}
Let $S\subset D$ have real diameter $0<w\le1/32$, and take
$H_j/32<w\le H_j/16$. Among the levels $1\le i\le j$ at which the
closed interval spanned by $S$ has distance at most $\eps H_i/64$
from $C_i$, take the last, denoted by $l$. Set $l=0$ if none exists.
Later deformations through $j$ fix $S$, so $d_j\ge d_l$ on $S$.

If $l=0$, then $j\ge1$ and $S$ stays on one side of $1/2$. From the
nearer endpoint all distances are at most $B_0$, so
Lemma~\ref{lem:tent} gives $|S|^*\le\diam_{d_0} S$. If $l>0$, take
the corresponding $e\in C_l$. All points of $S$ before and after
moving lie within $w+\eps H_l/64+vH_l<H_l/8$ of $e$. On one side
use Lemma~\ref{lem:tent} with the supremum of the original distances
to $e$. If both sides occur, $V_{l,e}$ is unclipped and its oscillation
is at least $w$. In all cases
\[
 |S|^*\le\diam_{d_j} S\le\diam_d S+2LvH_j\le (1+\eps)\diam_d S.
\]
Here $64Lv=\eps L(1-c)\le\eps a/2$ by $b\le3\nu/2$ and
$\diam_d S\ge aw$. Apply the estimate to the parts in $D$ of a
cover at sufficiently small $d$-scale. This proves
\eqref{eq:lower-length}, in particular positivity of length.

\subsection{Folding across a grid point}

We claim, for $s\in D$ and $0<r<\min(1/32,(1-a\nu)/(2b))$, that
\begin{equation}\label{eq:extra}
 |\{t\in D:d(s,t)<(1+\eps)r\}|\ge(1+k\delta)r .
\end{equation}
Choose $4r\le H_j<8r$. By \eqref{eq:limit}, $d_j(s,t)\le r$
implies $d_\infty(s,t)<(1+\eps)r$ since $16Lv<\eps$.
In the same open level-$j$ interval $n>j$, so
$aR\le a\Delta+4Gr$. There $d_j(s,t)\le r$ suffices for both terms
of \eqref{eq:R}.

If $[s-\nu r,s+\nu r]$ contains no grid point of level $j$, it stays
in the same interval and gives length $2\nu r\ge(1+k\delta)r$.
Otherwise there is a unique such point $e$, say $e\in C_i$.
Write $s=e+\sigma u$ with $0<u\le\nu r$ and $\sigma=\pm1$.
On $|t-e|\le br$, $t\in[0,1]$, we have $d_j(s,t)=d_i(s,t)$.
For $i<l\le j$, other new centres are at least $H_l-br>H_l/2$
away from the entire interval. Their displacements vanish, their
clipped coordinates are constant there and their tents vanish since
the support ends before $2B_l$. Other centres of $C_i$ also have
vanishing tents. When $i=0$ this uses the upper bound on $r$, since
$1-br>(1+a\nu)/2$.

Use the set $Q(u,r)$ of Lemma~\ref{lem:tent}. At $i=0$ take
$t=e+\sigma z$ for $z\in Q(u,r)$. These points satisfy $d_0(s,t)\le r$
and stay in the same level-$j$ interval after discarding grid points.
For $i>0$ abbreviate $P=P_i$ and take
\begin{equation}\label{eq:fold}
 t=\begin{cases}
 e+\sigma z,&0<z\le P(u)+\nu r,\\
 e-\sigma(z-P(u)-\nu r),&z>P(u)+\nu r .
 \end{cases}
\end{equation}
These isometries of real intervals have disjoint images. Discard the
countably many exceptional binary endpoints. Since $br<H_i$, the
moved points lie in the same open level-$(i-1)$ interval.

On the first branch $\rho_i(s,t)\le d_+(u,z)\le r$ and
\[
 P(z)-P(u)\le\max\{z-P(u),cz\}\le\nu r,\qquad
 P(u)-P(z)\le u\le\nu r.
\]
Thus both the recursive metric and the clipped differences are at most
$r$. There is no other level-$j$ grid point between $s$ and $t$.
On the second branch let $w=z-P(u)-\nu r>0$. Now
$vH_i\le P(u)<(b-\nu)r$, and
\[
 \Delta=u+w\le(b-\nu)r,\qquad
 P(u)+P(w)\le z-\nu r+vH_i\le2(b-\nu)r\le\nu r .
\]
The first bound gives $\rho_i\le L\Delta\le r$, the second controls
the recursive and clipped terms. Here $n=i$, so $GH_n<r/2$ by
\eqref{eq:bridge} and $R<r$. This proves \eqref{eq:extra} on both
branches.

For a centre in $\Sigma\setminus D$, approximate the centre by points
of $D$ and use \eqref{eq:extra} at any slightly smaller radius. The set of real parameters in \eqref{eq:extra} is measurable,
since the binary coding is continuous at every nondyadic point.
By \eqref{eq:lower-length}, at every $x\in\Sigma$,
\begin{equation}\label{eq:fold-density}
 \copyeq{2 Theta_*(Sigma,x) >= (1+k delta)/(1+epsilon)^2}
 {2\den^1(\Sigma,x)\ge\frac{1+k\delta}{(1+\eps)^2}.}
\end{equation}

\subsection{The planar comparison}

For $x=(x_j)_{j\ge1}$ let $s(x)=\sum_j x_j2^{-j}$ and define
\[
 y(x)=\sum_{j\ge1}(-1)^j x_j2^{-j},\qquad
 \Psi(x)=(s(x),3G y(x)/4)\in\R^2 .
\]
At a first differing digit $n$ move both strings to the intervening
dyadic boundary, completing the left string with ones and the right
string with zeros. The two boundary values of $y$ differ in absolute
value by $4H_n/3$. In either move all changed digits change in the
same direction, so the total absolute change of the two $y$ values
is at most $\Delta$. Comparing the two Euclidean lengths gives
\[
 (1-3G/4)R\le|\Psi(x)-\Psi(x')|\le(1+3G/4)R.
\]
By \eqref{eq:compR} the distortion from $(\Sigma,d)$ is at most
\begin{equation}\label{eq:plane}
 \frac{1+3G/4}{1-3G/4}\,\frac{L}{a}\sqrt{1+64(b-\nu)^2}.
\end{equation}
To quantify the cost, take $\delta=h^2/2$ and $\eps=h^4$ as
$h\downarrow0$. These choices are admissible by \eqref{eq:para}.
Then $G=O(h^4)$ and $b-\nu=h+h^2/2$. The distortion bound
\eqref{eq:plane} and the lower bound in \eqref{eq:fold-density}
therefore give
\begin{equation}\label{eq:smallh}
 \copyeq{Dist(Psi) <= 1+h+O(h^2), inf_(x in Sigma) Theta_*^1(Sigma,x) >= (1+h^3/(2(2-h)))/(2(1+h^4)^2) = 1/2+h^3/8+O(h^4)}
 {\begin{aligned}
 \operatorname{Dist}(\Psi)&\le 1+h+O(h^2),\\
 \inf_{x\in\Sigma}\den^1(\Sigma,x)
 &\ge\frac{1+h^3/(2(2-h))}{2(1+h^4)^2}
 =\frac12+\frac{h^3}{8}+O(h^4).
 \end{aligned}}
\end{equation}

\section{Realization in smooth finite-dimensional norms}\label{sec:real}

A direct construction gives a dimension bound for the examples above.
The general reduction in the next sections will not require an
ultrametric comparison.

\begin{lemma}\label{lem:tree}
Let $X$ be the boundary of a rooted tree of branching at most $b_0$
with a metric satisfying, for each distinct pair with $n$ common
initial edges,
\[
 c_0 2^{-n}\le d(x,y)\le2^{-n},\qquad 0<c_0\le1 .
\]
For $0<\xi<1/8$ there is a map to $\ell_\infty^N$ satisfying
\begin{equation}\label{eq:tree}
 (1-4\xi)d(x,y)\le\|F(x)-F(y)\|_\infty\le(1+2\xi)d(x,y).
\end{equation}
One may take
\[
 \begin{aligned}
 A&=\lceil\log_2(1/c_0)\rceil,\quad
 H=\lceil\log_2(1/(c_0\xi))\rceil,\quad \rho=c_0/(2+c_0),\\
 J&=\left\lceil\log(1+1/\xi)/\log(1+\rho)\right\rceil,\qquad
 N=(J+H)b_0^{A+H}.
 \end{aligned}
\]
\end{lemma}

\begin{proof}
At scale $u=2^{-j}$ in each cylinder of depth $\max(0,j-A)$ label
one point of every nonempty descendant cylinder of depth $j+H$,
repeating points to fill $b_0^{A+H}$ labels. For label $i$ let
$f_{j,i}$ be the distance to the corresponding point in one's own
cylinder, truncated at $u$. This function is $1$-Lipschitz since
distinct parent cylinders are separated by at least $u$. If $n=j$
the label for $x$'s descendant gives a difference at least
$d(x,y)-2u2^{-H}$.

To make the coordinate constant below a finite scale, let $P_m$ map
each cylinder of depth $m$ to one representative. Use
\[
 t_l=\min\{1,\xi((1+\rho)^l-1)\},\quad
 w_l=t_l-t_{l-1},\quad
 g_{j,i}=\sum_{l=1}^J w_l f_{j,i}\circ P_{j+l}.
\]
The weights sum to one. For every integer $s\ge0$,
\begin{equation}\label{eq:weights}
 2\sum_{l>s} w_l2^{s-l}\le
       \frac{2\rho}{1-\rho}(t_s+\xi)=c_0(t_s+\xi).
\end{equation}
Indeed $w_{s+m}\le\rho(t_s+\xi)(1+\rho)^{m-1}$ for $m\ge1$.
Taking $s=0$ bounds the uniform approximation error by $c_0\xi u/2$.
When $n\ge j$ put $s=n-j$. The terms with $l\le s$ have identical
values on the pair. The remaining difference is at most
\[
 (1-t_s)d(x,y)+c_0(t_s+\xi)2^{-n}\le(1+\xi)d(x,y).
\]
For $n<j$ the same bound follows from the uniform error. At $n=j$
the selected label still gives at least $(1-3\xi)d(x,y)$.

For each label and residue class modulo $J+H$ sum $g_{j,i}$ over
$j\ge0$ in that class. The sums converge uniformly. Terms with
$j+J\le n$ cancel in the difference, so among $j\le n+H$ at most
one term contributes per coordinate. The entire remaining tail is at
most $\sum_{j>n+H}2^{-j}\le\xi d(x,y)$. Use the class of $n$ for the
lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:smooth}]
For two metrics with $l d\le d'\le u d$, length changes by factors
between $l$ and $u$, and $B_{d'}(x,r)\supset B_d(x,r/u)$. Thus
\begin{equation}\label{eq:transfer}
 \copyeq{Theta^1_(*,d')(X,x) >= (l/u) Theta^1_(*,d)(X,x)}
 {\Theta^1_{*,d'}(X,x)\ge (l/u)\Theta^1_{*,d}(X,x).}
\end{equation}
Pure unrectifiability is preserved by pulling back Lipschitz images on
the portions meeting the new set. When two sequences first differ at $n$, they have $n-1$
common digits. Rescaling \eqref{eq:compR}, we can therefore apply
Lemma~\ref{lem:tree} with
\[
 b_0=2,\qquad c_0=\frac{aG}{L\sqrt{1+64(b-\nu)^2}\sqrt{4+G^2}}.
\]
For any fixed $N$,
\[
 \|v\|_\infty\le\|v\|_{2m}\le N^{1/(2m)}\|v\|_\infty .
\]
These even norms are strictly convex, hence uniformly convex in finite
dimension, and their unit spheres are regular real analytic level
sets. First take $h=h_*$, $\delta=\delta_*$ and $\eps$ small in
\eqref{eq:fold-density}, then $\xi$ small and finally $m$ large.
This gives any lower bound strictly below $\theta_0$. 

For \eqref{eq:nearplane}, fix $(8\beta)^{1/3}<\lambda<1$ and take
$h=\lambda\eta$ in \eqref{eq:smallh}. For sufficiently small $\eta$
the distortion bound is strictly less than $1+\eta$ and the density
bound strictly exceeds $1/2+\beta\eta^3$. Fix this $\eta$. The map
into $\ell_{2m}^N$ has distortion at most
$D_0=N^{1/(2m)}(1+2\xi)/(1-4\xi)$. By \eqref{eq:transfer} the
density bound is divided by at most $D_0$, and composing the planar
map with the inverse on the image multiplies its distortion by at
most $D_0$. Choose $\xi$ small and then $m$ large, after $N$ is
known, so both strict inequalities persist.
\end{proof}

\section{From arbitrary metrics to finite-dimensional norms}\label{sec:univ}

The explicit examples were comparable to ultrametrics. We now remove
that assumption. The next theorem is the metric part of the reduction
in Theorem~\ref{th:theta}. We will use all radii in the packing
hypothesis at once.

\begin{theorem}\label{th:embed}
Suppose that for every $x\in X$, $R>0$ and finite family of points
$\copyeq{x_i in B_X(x,R)}{x_i\in B_X(x,R)}$ with $\copyeq{0 < r_i <= R}{0<r_i\le R}$,
\begin{equation}\label{eq:mixed}
 \copyeq{d(x_i,x_j) >= max(r_i,r_j) for i != j implies sum_i r_i <= A R}
 {d(x_i,x_j)\ge\max(r_i,r_j)\ \ (i\ne j)
       \quad\Longrightarrow\quad\sum_i r_i\le A R.}
\end{equation}
For $0<\epsilon<1$ there is an integer $N=N(A,\epsilon)$ and a map
$\copyeq{F: X -> ell_infinity^N}{F:X\to\ell_\infty^N}$ with
\begin{equation}\label{eq:global}
 \copyeq{(1-epsilon) d(x,y) <= norm_inf(F(x)-F(y)) <= d(x,y)}
 {(1-\epsilon)d(x,y)\le\|F(x)-F(y)\|_\infty\le d(x,y).}
\end{equation}
\end{theorem}

In particular the theorem applies to $1$-Ahlfors regular spaces,
with the upper mass bound also imposed at large radii in the bounded
case. Indeed use disjoint balls of radii $r_i/2$ in the ball of radius
$2R$. A lower mass bound is needed only through the diameter, since
in a family of at least two points each radius is at most the diameter.
For bounded spaces the upper bound beyond the diameter follows from
finite total mass, allowing the constant to change. Graham
\cite[Theorem~1]{Graham} obtains Euclidean bi-Lipschitz embeddings
under a regular map assumption. Here in dimension one no such map is
needed, and the near-isometry is for the supremum norm. Passing
to a Euclidean target directly can cost a factor $\sqrt N$.
In the density application this factor would destroy the excess
over one half. The supremum norm allows passage instead to an
even-power norm chosen after $N$ is fixed.

\subsection{Outline of the embedding argument}

We must realize each pair almost isometrically in at least one real
coordinate. A collection of directed pairs can be realized in one
coordinate precisely when all the resulting difference constraints
have no negative cycle. Long cycles matter. We first combine pairs
that already share one good coordinate, by controlling the sum of
radii from other groups near any short path. We then construct these
groups on a tree of nets. Whenever a coordinate has to change we charge
the change to an increase in image length along a curve. Finally we
assign colours to groups, splitting off a small total scale of smaller
boxes when conflicts occur. One coordinate suffices per colour.

The dependence of the estimates matters. Section~\ref{sec:glue}
bounds the cost of combining groups. Section~\ref{sec:path}
controls the scales where interval approximation fails. In
Section~\ref{sec:regions} the resulting estimate counts changes of
coordinate along a path, without reference to any colouring.
Section~\ref{sec:colour} uses this uniformity to bound the number
of colours before returning to arbitrary pairs.

Throughout this proof $X$ may be assumed finite, with diameter $D>0$.
Indeed after subtracting the values at a base point $o$, each coordinate
at $x$ is confined to $[-d(x,o),d(x,o)]$. The pairwise conditions
\eqref{eq:global} are closed, and a solution on every finite set
containing $o$ with the same $N$ gives a solution by compactness.

\subsection{A finite sample and its measure}\label{sec:boxes}

Take scales $s$ in a geometric progression of ratio $16$ consisting
of powers of two. Use a top scale in $(D,16D]$ and stop at a common
scale $s_0$ smaller than the minimum distance, repeating singleton
levels further when convenient. At each level take a maximal
$s$-separated net, connecting each centre to a nearest one at the
next coarser level. The net need not contain the previous net.
A box $Q$ is the set of bottom points below a centre $z_Q$ at scale
$s_Q$. We keep its level as part of its identity. Then
\begin{equation}\label{eq:box}
 B_X(z_Q,s_Q/4)\subset Q\subset B_X(z_Q,2s_Q).
\end{equation}
The upper inclusion follows by summing a geometric series. For the
lower, the ancestor one level down of a point in the inner ball is
within $(1/4+1/15)s_Q$ of $z_Q$, so its parent is forced. This also
proves that the boxes are nonempty. Centres of incomparable boxes
are separated by at least one quarter of the larger scale.

It is useful to have a Borel measure $\mu$ on an ambient metric space
$Y$ containing $X$ isometrically, with
\begin{equation}\label{eq:ambient}
 r\le\mu(B_Y(x,r))\quad(0<r\le D),\qquad
 \mu(B_Y(x,r))\le C_* r\quad(r>0),\qquad x\in X,
\end{equation}
where $C_*$ depends only on $A$. The disjoint-ball argument above
recovers \eqref{eq:mixed} up to constants. For the converse set
\[
 m_Q=\max\{s_Q,\ \sum_{U\ {\rm child\ of}\ Q}m_U\},\qquad
 h_Q=m_Q-\sum_{U\ {\rm child\ of}\ Q}m_U .
\]
Then $m_Q$ is the largest sum of scales of incomparable nodes in the
subtree rooted at $Q$. For any such
family, take the centres with radii equal to one quarter of their
scales in $B_X(z_Q,3s_Q)$. By \eqref{eq:box} and \eqref{eq:mixed},
$s_Q\le m_Q\le12A s_Q$. Use $Y=X\times[0,\infty)$ with the maximum
metric, identifying $X$ with height zero. Place mass $h_Q$ at
$(z_Q,s_Q)$ for each nonterminal box, and Lebesgue measure on each
terminal vertical interval $[0,s_0]$. Every subtree has mass $m_Q$.

For $s_0\le r$ up to the top scale, group the contributing subtrees
at the largest scale at most $r$. Their centres are within $3r$ of
$x$ and are $r/16$-separated, so their number is bounded in terms of
$A$. For larger radii use the root. Below $s_0$ only the vertical
interval over $x$ contributes. For the lower bound, if $s_0\le r/8$,
take the box containing $x$ of scale in $(r/128,r/8]$. Its entire
subtree contributes. Otherwise use the interval over $x$. A fixed
rescaling gives \eqref{eq:ambient}. The measure may be constructed
before choosing any subsequent trees on $X$.

We use $\lesssim$ with constants independent of the sample size and
the number of scales. Dependence on $A$ and on fixed parameters is
allowed. Two consequences used repeatedly are
\begin{itemize}
 \item a $u$-separated set in a ball of radius $r\ge u$ has at most
 $O(r/u)$ points, so $X$ is doubling,
 \item incomparable boxes of scales at most $C r$ with centres in
 a ball of radius $C r$ have total scale $O_C(r)$.
\end{itemize}
Both follow directly from \eqref{eq:mixed}. Here doubling means a
uniform bound on the number of balls of half the radius needed to
cover a ball.

\section{Combining real coordinates}\label{sec:glue}

A path $P$ here is any finite nonempty list of points of $X$, including
a single point. Write $\ell(P)$ for the sum of consecutive distances
and $d(z,P)$ for distance to its vertex set. A family of centres and
scales $(z_i,s_i)$ satisfies the \emph{path estimate} if, for every
fixed $C\ge1$, every $P$ and every $R>0$,
\begin{equation}\label{eq:path}
 \sum_{s_i\le R,\ d(z_i,P)\le Cs_i}s_i\lesssim_C R+\ell(P).
\end{equation}
Repeated visits do not increase the sum. We apply it to boxes and to
pairs, using their specified centres and scales.

\subsection{A cycle criterion}

Fix $0<\tau<1/8$ and set
\[
 \alpha=1-3\tau,\qquad K=100/\tau,\qquad \eta=\tau/100.
\]
Call a directed pair $(x_e,y_e)$ of length $r_e>0$ a request. Designate
one endpoint $z_e$ as centre, independently of the orientation.
Partition the requests into groups $g$. In each group suppose there is
a $1$-Lipschitz $f_g:X\to\R$ such that
$f_g(y_e)-f_g(x_e)\ge(1-\tau)r_e$. Let $b_g$ bound the diameter of
all endpoints of $g$. A \emph{mark} of $g$ is any $(z_e,s)$ from that
group with $r_e\le s\le b_g$. Allowing $s>r_e$ lets one mark stand
for several requests from the group.

\begin{lemma}\label{lem:glue}
One $1$-Lipschitz $f$ satisfies $f(y_e)-f(x_e)\ge\alpha r_e$ for all
requests provided the following two conditions hold.
\begin{enumerate}[label=(\roman*)]
 \item Marks of distinct groups with ratio of scales in $[1/2,2]$ have
 centre distance greater than $3K$ times the larger scale.
 \item For a mark $(x,s)$, take any path $P$ with $\ell(P)\le4Ks$,
 $d(x,P)\le3s$. Choose at most one mark $(x_i,s_i)$ from each other
 group, with $s_i<s/2$ and $d(x_i,P)\le3s_i$. If the balls
 $B_X(x_i,s_i)$ are pairwise disjoint, then
 \begin{equation}\label{eq:child}
 \sum_i s_i\le\eta s .
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
On the complete directed graph on $X$ give each ordinary arc its
distance as cost, and add reverse arcs $y_e\to x_e$ of cost
$-\alpha r_e$. In the absence of a negative cycle, minimum costs from
one vertex give the desired function. Conversely the function rules
out every negative cycle by summation. Equivalently, in any cyclic
list of requests the sum of the distances from each head to the next
tail must be at least $\alpha$ times the sum of request lengths, as one
sees by traversing the list in reverse and shortcutting ordinary arcs.

The obstruction can require more than two requests. Consider six
points in cyclic order with successive edge lengths $2,1,2,1,2,1$
and shortest-path distance. Orient each edge of length $2$
clockwise. For any two of them the closing distances are $1$ and $4$,
and factor one is possible for each pair. For the first two requests
use the successive values $0,2,1,3,2,1$ and rotate for any other
pair. For all three the
closing distances sum to $3$, and the factor is at most $1/2$.
Alternating the values zero and one attains $1/2$.

Suppose there is a negative closed walk. Minimize first its number of
negative arcs, then the total number of arcs. The cycle is simple, by
splitting at a repeated vertex. Any contiguous segment omitting a
negative arc has cost at least minus its endpoint distance, by closing
it with an ordinary arc and using minimality.

For each group used let $s_g$ be the diameter of the endpoints of
its used requests. Choose one used centre for a mark of this scale.
Let $R=s_{g_*}$ be largest. Cut the cycle at two vertices realizing
that diameter in $g_*$. Among the marks other than that of $g_*$,
choose disjoint open balls greedily in decreasing scale. Assign each
rejected mark to a chosen ball it meets of at least its size. All
endpoints of requests in such a cluster are within $3s$ of the chosen
centre of scale $s$.

On each of the two paths, if there is a negative arc outside
$g_*$, find the first such arc.
Replace the segment from that arc through the last arc of its cluster
on this path by one step, then repeat on the remaining suffix. Arcs
of $g_*$ inside these segments are included. Each cluster causes at
most two replacements. Each replaced segment omits a negative arc.
Indeed, if all the negative arcs lie on one of the two paths, its first
and last arcs belong to $g_*$, since each cutting vertex is incident
to a used arc of $g_*$. The replacement segments begin and end with
arcs from other groups. Thus each segment costs at least $-6s$, and
the new step has length at most $6s$.

Let $S$ sum the scales of clusters causing replacements, once each.
Let $P_0$ be the length in the metric of the shortened closed walk.
Both cutting vertices remain, so $P_0\ge2R$. Write
$\phi=(1-\tau)f_{g_*}$. Every unreplaced arc $u\to v$ has cost at least
$\phi(v)-\phi(u)+\tau d(u,v)$. This uses
$(1-\tau)^2-\alpha\ge\tau$ on the reverse arcs. On a replacement step
the original cost falls short of this bound by at most $12s$.
Telescoping gives
\begin{equation}\label{eq:negative}
 2R\le P_0,\qquad \tau P_0<24S .
\end{equation}

Parametrize the shortened walk by a circle of circumference $P_0$.
Position the mark for $g_*$ at the first cutting vertex and one mark
for each counted cluster at the start of one of its replacement steps.
Each position has a vertex within $3s$ of its mark's centre.
Choose disjoint closed arcs of radii $Ks$ in decreasing order,
starting with $g_*$. Assign rejected marks to an intersecting selected
arc, calling that mark the parent. A child is within circular distance
$2Ks$ of the position of its parent of scale $s$. Its centre is within
$(2K+6)s$ of the parent's centre and hence, by (i), its scale is
less than $s/2$. The corresponding vertices, including the parent's,
in circular order along this portion form a path of length at most
$4Ks$ (use one full turn if necessary). The children's balls are
disjoint by the first selection. Thus (ii) bounds their scale sum by
$\eta s$.

If only the first arc was selected, $24S\le24\eta R<2\tau R$,
contradicting \eqref{eq:negative}. Otherwise every selected arc has
length $2Ks$, since an arc covering the circle would meet all the
others. Thus $R+S\le(1+\eta)P_0/(2K)$ and
$24S\le12(1+\eta)P_0/K<\tau P_0$, again impossible.
\end{proof}

\subsection{Requests with a path estimate}

\begin{lemma}\label{lem:single}
If $(z_e,r_e)$ satisfy \eqref{eq:path}, a bounded number of
$1$-Lipschitz coordinates suffices to realize all the requests with
factor $\alpha$, even for prescribed orientations. The bound depends
only on $A,\tau$ and the constants in \eqref{eq:path}.
\end{lemma}

\begin{proof}
Take each request as a group with $b_g=r_e$ and use distance from
its tail as $f_g$. Colour in increasing order of size, requiring
Lemma~\ref{lem:glue} within each colour. At a request of size $s$
only boundedly many colours violate (i), by \eqref{eq:path} for the
one-point path at its centre. To test (ii) it suffices to use the new
request as parent. For each of $n$ further excluded colours take a
witness path $P_j$ and a disjoint family violating \eqref{eq:child}.
Let $E_j$ be the union in $Y$ of the witness balls with radii divided
by three. They are disjoint within a colour even in $Y$, since the
original centres have distance at least the larger radius. Thus
$\mu(E_j)\ge\eta s/3$ by \eqref{eq:ambient}.

For $F=\sum_j\ind_{E_j}$ we have
\[
 \int F^2\,\dd\mu\lesssim ns .
\]
Indeed, for the intersections where the smaller ball belongs to $j$,
the larger ball of original radius $t$ has centre within $5t$ of
$P_j$. Charge its mass only once for this $j$, by disjointness.
The sum of the larger radii over all colours for this fixed path is
$O(s)$ by \eqref{eq:path} since each request belongs to one colour.
Explicitly, for each $j$ fix one larger ball. The intersections
assigned to it are disjoint subsets of that ball, so their total
mass is at most its mass, even if there are many smaller balls of
colour $j$. Summing first for this $j$ and then over $j$ counts all
cross terms up to a factor of two. The diagonal terms obey the same
estimate. All balls lie within
$(4K+10)s$ of the new centre. By Cauchy--Schwarz and
\eqref{eq:ambient}, $(n\eta s/3)^2\lesssim ns^2$. The number of
forbidden colours is bounded. Apply Lemma~\ref{lem:glue} in each colour.
\end{proof}

\section{Boxes near a path}\label{sec:path}

To use the preceding lemmas we have to distinguish scales where a
single coordinate can be kept from scales where it must be changed.
We establish two estimates. The first controls the boundary of a box.
The second shows that near a path there are few scales at which a
local interval approximation fails.

\subsection{Boundary estimates}

For $C\ge1$ and $u>0$, let $E_u(Q)$ consist of points of $X$
within $Cu$ of both $Q$ and $X\setminus Q$. Let $N_u(Q)$ be the
largest cardinality of a $u$-separated subset of $E_u(Q)$.
We use distance infinity to the empty set.

\begin{lemma}\label{lem:bd}
For $u_j=2^{-j}s_Q$,
\begin{equation}\label{eq:bd}
 \sum_{j\ge0}u_j N_{u_j}(Q)\lesssim_C s_Q,\qquad
 u_j N_{u_j}(Q)\lesssim_C\frac{s_Q}{1+j}.
\end{equation}
\end{lemma}

\begin{proof}
Suppose $Q\ne X$. At each scale $u=u_j$ take a maximizing set.
Move each point to the centre $v$ of its box at scale in $(u/16,u]$,
repeating singleton levels if necessary. This costs at most $2u$.
That box stays on one side of the boundary, and
\eqref{eq:box} gives
\[
 u/64\le\max\{d(v,Q),d(v,X\setminus Q)\}\le(C+2)u .
\]
On the ambient ball of centre $v$ and radius $u/256$ the same maximum
lies between $3u/256$ and $(C+3)u$. These balls thus overlap at only
boundedly many scales, and within one scale have bounded multiplicity
by separation of the original points. They are all within $(C+5)s_Q$
of $z_Q$. Since $s_Q/4\le D$, \eqref{eq:ambient} gives the first
bound. For $u\le w\le s_Q$, cover $E_u(Q)\subset E_w(Q)$ by balls
from a maximal $w$-separated set and use linear packing to obtain
$uN_u(Q)\lesssim wN_w(Q)$. Sum this comparison over the coarser scales
to obtain the second bound.
\end{proof}

\subsection{A connected space containing the vertices}

\begin{lemma}\label{lem:MST}
The vertex set $V$ of a path $P$ embeds isometrically in a compact
connected doubling space $\Gamma$ with $\HH^1(\Gamma)\le3\ell(P)$.
Its doubling constant is bounded in terms of $A$.
\end{lemma}

\begin{proof}
Take a minimum spanning tree of $V$, of total length at most $\ell(P)$.
The singleton case is immediate. Above each $v\in V$ take a vertical
interval of height the longest incident edge length. Give their union
the metric $\max\{d(v,v'),|t-t'|\}$. For each tree edge $vv'$ of
length $w$ attach a separate interval of length $w$ joining $(v,w)$
to $(v',w)$. These intervals will be called bridges. Allow direct
travel at the specified metric between any two points of the vertical
part. Travel off the interior of a bridge must go through an endpoint.
Each bridge has length equal to the existing endpoint distance, so
shortcuts through bridges do not change the vertical part's metric.
All intervals embed isometrically. The vertical lengths sum to at most
twice the tree length. This proves all but doubling.

Removing tree edges of length at least $u$ leaves components separated
by at least $u$, by the exchange property of a minimum tree. Thus
the number of edges of lengths in $[u,Cu]$ with an endpoint in a ball
of radius $Cu$ is bounded in terms of $C,A$. Both endpoints are in the
doubled ball, which meets boundedly many components, and after
contraction the edges form part of a tree.

A ball of radius $r$ missing the vertical part lies on one bridge.
Otherwise enclose it in a ball of radius $2r$ about $(v,t)$ on the
vertical part. The vertical portion admits a bounded cover by balls
of radius $r/4$ by doubling of the maximum product. Points reached
on bridges of length at most $r/4$ are within $r/4$ of a reached
endpoint. A longer bridge must have an endpoint with base within
$2r$ of $v$ and height $w$ within $2r$ of $t$. For $t\le4r$ we have
$r/4<w\le6r$, and for $t>4r$ we have $t/2<w<3t/2$. In either case
the tree estimate just proved bounds the number of bridges. On each,
only portions within $2r$ of the ends need covering.
\end{proof}

\subsection{Approximating by an interval}

We use the following consequence of David and Schul
\cite[Corollary~B, Definition~2.1 and \S6.2]{DS}. In a compact connected doubling curve of finite length use nested
dyadic nets with spacing $s$. Take the curve itself as the ambient
metric space.
Take open balls of radii $L_0 s$, $L_0\ge10$ fixed, at the net points.
For fixed $\omega>0$, the sum of $s$ over the balls of diameter less
than one tenth of the curve diameter for which there is no map
$\psi$ to $(-L_0s,L_0s)$ satisfying
\begin{equation}\label{eq:DS}
 \copyeq{abs(abs(psi(v)-psi(w)) - d_Gamma(v,w)) < omega s for all v,w in the ball, dist(t,im psi) < omega s for -L_0 s < t < L_0 s}
 {\begin{aligned}
 \big|\,|\psi(v)-\psi(w)|-d_\Gamma(v,w)\,\big|&<\omega s
                       &&\text{for all }v,w\text{ in the ball},\\
 \dist(t,\operatorname{im}\psi)&<\omega s
                       &&(-L_0s<t<L_0s)
 \end{aligned}}
\end{equation}
is bounded by a constant times the curve length. Indeed the interval approximation number in
\cite[eq.~(1.7)]{DS} is the infimum of the sum of the two supremum
errors divided by the radius. Failure forces this number to be at
least $\omega/L_0$. No continuity of $\psi$ is required. Use exponent $3>2$ in their sum. The constant depends
only on the doubling constant, $L_0$ and $\omega$.

Fix a path $P$, $R>0$ and $C\ge1$. Consider boxes with $s=s_Q\le R$,
$d(z_Q,P)\le Cs$. Use $\Gamma$ of Lemma~\ref{lem:MST} and set
$M=C+100$. For $0<\omega<10^{-3}$ the following three failures
together cost $O_{C,\omega}(R+\ell(P))$ in sum of scales.
\begin{enumerate}[label=(\alph*)]
 \item Some point in $B_X(z_Q,Ms)$ is farther than $\omega s$ from
 $V$.
 \item Some vertex of $V$ within $Ms$ of $z_Q$ has a tree edge of
 length greater than $\omega s$ incident to it.
 \item At a chosen net point within $s$ of a vertex within $Cs$ of
 $z_Q$ the ball in $\Gamma$ of radius $4Ms$ fails \eqref{eq:DS}.
\end{enumerate}
For (a), around each witnessing point take an ambient ball of radius
$\omega s/3$. The distance to $V$ there is between $2\omega s/3$ and
$(M+C+1)s$. Thus multiplicities across scales are bounded, and so are
those at a fixed scale since $z_Q$ are separated. All the balls are
within $\ell(P)+(M+C+1)R$ of the first vertex. If a witness exists
then $\omega s<D$, so \eqref{eq:ambient} applies. For (b) an edge of
length $w$ pays for boundedly many centres per scale with $s<w/\omega$,
a geometric sum $O_{C,\omega}(w)$. For (c) the multiplicity at a given
net point and scale is bounded since the base vertices are isometric
in $\Gamma$. Apply the interval estimate with $L_0=4M$. Balls of
diameter at least $D(\Gamma)/10$ require $s\ge D(\Gamma)/(80M)$,
so only boundedly many centres per scale can occur near $V$ and the
sum is $O_C(R)$. If $V$ is a singleton all boxes already have this
last estimate.

\begin{lemma}\label{lem:bad}
Fix $0<\xi<10^{-4}$. The boxes failing either of the following two
tests satisfy \eqref{eq:path}.
\begin{enumerate}[label=(\roman*)]
 \item Any two points of $B_X(z_Q,10s_Q)$ can be joined inside
 $B_X(z_Q,40s_Q)$ by a chain of steps less than $\xi s_Q$.
 \item There is a $1$-Lipschitz $F:X\to\R$ with
 \begin{equation}\label{eq:flat}
  |F(x)-F(y)|\ge d(x,y)-\xi s_Q\quad (x,y\in Q).
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Take $\omega<\xi/100$ outside the three failures. Approximate each
point in $B_X(z_Q,10s)$ by a vertex of $V$ within $\omega s$. These
vertices and a vertex $v_0$ within $\omega s$ of $z_Q$ lie in the ball
of (c). The $\psi$ values of the approximating vertices give a map on
$Q$ of additive error at most $3\omega s$. For this map $f$, use
$F(x)=\inf_{y\in Q}(f(y)+d(x,y))$ on $X$. On $Q$ we have
$f-3\omega s\le F\le f$, proving (ii).

For (i) subdivide the interval between the two approximating values in
steps at most $\omega s$. Use the second part of \eqref{eq:DS} to lift
the subdivision to the ball, keeping the two original vertices at
its ends. Each lifted point is within $12s$ of $v_0$ by the first
part of \eqref{eq:DS}. A vertical point there has base near $z_Q$,
and a bridge point is reached through an endpoint whose base is also
near $z_Q$. In each case (b) bounds the distance to a vertex by
$2\omega s$. Consecutive lifted points were at distance at most
$4\omega s$, so the resulting vertex chain, with the original points
adjoined, has the required step and location.
\end{proof}

\section{Where a coordinate changes}\label{sec:regions}

Fix $0<p<1/8$ and a large dyadic $B$ with $2/B<p/10$.
For now assume there is at most one request per box and its designated
centre $x_Q$ satisfies
\begin{equation}\label{eq:inside}
 x_Q\in Q,\qquad d(x_Q,X\setminus Q)\ge p s_Q,\qquad
 s_Q/B\le r_Q=d(x_Q,y_Q)\le 2s_Q/B .
\end{equation}
Both endpoints belong to $Q$. Orientations will be chosen using the
coordinates. We explain first how to divide the tree into connected
subtrees, called regions, so that one coordinate works throughout
each region.

For a small $\xi$ to be fixed below, isolate each box that fails a test
of Lemma~\ref{lem:bad} as a one-box region. Use distance from one
endpoint if the box has a request. At the root, just below an isolated
box, or when the inherited $1$-Lipschitz function $g$ fails
\[
 |g(x_Q)-g(y_Q)|\ge(1-\tau)r_Q,
\]
start a new region. Unless isolated, use a function $F$ as in
\eqref{eq:flat} there. Take $\xi<\tau/B$ so the new function works
on that box. Elsewhere inherit the parent function. Orient all
requests by increasing values of the region's function. In either
orientation $x_Q$ remains the designated centre, i.e.\ $z_e$ in
Section~\ref{sec:glue}.

\begin{proposition}\label{prop:starts}
For sufficiently small $\xi$ depending only on $A,\tau,B,p$, the top
boxes of the regions satisfy \eqref{eq:path}.
\end{proposition}

\begin{proof}
Fix $C,P,R$ as in \eqref{eq:path}. Adjoin to the top boxes being counted
their ancestors up to the largest available scale at most $R$. The
result is a forest, with centres still within $(C+4)s_Q$ of $P$ by
\eqref{eq:box}. Its roots have total scale $O_C(R+\ell(P))$: divide
the vertices of $P$ by cumulative length in intervals of the root
scale and use separation within each interval. Use the original
function at each forest root. In the rest of each such tree keep the
original changes on the forest and continue unchanged off it down to
the bottom. The changes under consideration have the same inherited
functions as before.

\emph{Total change of image length.}
Use $\Gamma$ for $P$ as above. Extend each function from $V$ to the
vertical parts by constancy and to the bridges by affine interpolation.
It remains $1$-Lipschitz by the definition of the metric. For a box
$Q$ let $Z_Q$ consist of the vertical intervals over $V\cap Q$ and
just those bridges with both bases in $Q$. Write
$m_Q(f)=|f(Z_Q)|$, with value zero if $Z_Q$ is empty. This is at most
$4s_Q$, since the range is between the extreme values on $V\cap Q$.
With the same function the sum of the children's image lengths plus
the lengths of bridges joining different children is at least the
parent's image length. Each bridge is charged at most once, at the
first separation of its bases. Telescoping over the trees gives
\begin{equation}\label{eq:switch}
 \sum_Q (m_Q(F_Q)-m_Q(g_Q))\le 4\ell(P)
\end{equation}
over all changes below the forest roots, where $g_Q$ is the inherited
function and $F_Q$ is its replacement. More explicitly, write $F_Q=g_Q$
at unchanged boxes. Write $b_Q$ for the total length of bridges
first split at $Q$. Summing
\[
 m_Q(F_Q)\le \sum_{U\text{ child of }Q}m_U(g_U)+b_Q
\]
over the nonterminal boxes gives the left side of \eqref{eq:switch}
after moving inherited terms to the left, discarding nonnegative
root terms and adding terminal terms. Terminal images have total
length at most $\HH^1(\Gamma)$ since the terminal sets $Z_Q$ are
disjoint. The split bridges cost at most $\ell(P)$.

Isolated boxes and their children have total scale $O_C(R+\ell(P))$
by Lemma~\ref{lem:bad}, since the number of children is bounded and a
parent of a counted child has scale at most $16R$. The same bound
holds for failures (a)--(c) of Section~\ref{sec:path} with $C+4$
and $\omega=\xi/200$. Negative contributions from these boxes are
bounded in absolute value by four times their scales. It remains to
bound each other change from below.

\emph{Gain at a change.}
Write $s=s_Q$, $F=F_Q$, $g=g_Q$. On $Z_Q$ the extended $F$ preserves
distances up to additive error $10\xi s$. Indeed by (b) every point
there lies within $2\omega s$ of a base in $V\cap Q$, and
\eqref{eq:flat} applies to the bases. Move $x_Q,y_Q$ to vertices
$u,v$ within $\omega s$ using (a). By \eqref{eq:inside} they are in
$Q$, and, for $\xi$ small,
\begin{equation}\label{eq:save}
 |g(u)-g(v)|\le |F(u)-F(v)|-\tau s/(2B).
\end{equation}
In fact the original saving is at least $\tau s/B-\xi s$ and moving
the two points costs at most $4\omega s$.

The image $F(Z_Q)$ is a finite union of closed intervals, possibly
points. If $V\subset Q$ it is an interval. Otherwise every connected
component of $Z_Q$ contains a base at which a tree edge leaves $Q$.
These bases are within $\omega s$ of $X\setminus Q$ by (b).
Choose a dyadic $u_0\in[\xi s,2\xi s)$ and cover them by a maximal
$u_0$-separated net in $E_{u_0}(Q)$ with boundary constant one.
Add intervals of radius $u_0$ about the $F$ values of the net points
to $F(Z_Q)$. Every original component meets an added interval.
In both cases fill gaps of length at most $10\xi s$ to get a set $J$.
With $N=N_{u_0}(Q)$ we have
\[
 \#\{\text{components of }J\}\le 1+N,\qquad
 |J|\le m_Q(F)+12u_0(1+N).
\]
Moreover $F(u)$ and $F(v)$ lie in one component. Repeat the lifting
of the interval in \eqref{eq:DS} from $\psi(u)$ to $\psi(v)$.
Each lift is within $d(u,v)+3\omega s$ of $u$, hence the vertices
after returning to $V$ are all in $Q$ by \eqref{eq:inside}.
Their $F$ values have steps at most $8\omega s$.

On the part of $Z_Q$ mapping by $F$ into a component $I=[l,r]$ of
$J$, the oscillation of $g$ is at most $|I|+10\xi s$. On the component
containing $F(u),F(v)$ there is a saving. Order them so $F(u)\le F(v)$.
For two points there with values $x\le y$ under $F$, put
$t=(x-l)+(r-y)$. The direct bound for their $g$ difference in absolute
value is $|I|-t+10\xi s$. Going via $u,v$ gives at most
$|I|+t-\tau s/(2B)+20\xi s$, by \eqref{eq:save} and
\[
 |x-F(u)|+|y-F(v)|\le t+|I|-(F(v)-F(u)).
\]
Average the bounds and sum over components. We obtain
\[
 m_Q(g)\le m_Q(F)+32u_0(1+N)-\tau s/(4B).
\]
By \eqref{eq:bd} with boundary constant one, $u_0(1+N)/s$ tends
uniformly to zero as $\xi\downarrow0$. In particular we may fix $\xi$
independently of $C,P,R$ so that the gain is at least $\tau s/(8B)$.
Now \eqref{eq:switch} and the estimates on the excluded boxes prove
the proposition.
\end{proof}

\begin{lemma}\label{lem:tour}
In one region let $W$ be a box and select incomparable boxes in that
region below $W$. One prescribed point from each selected box can be
visited by a path of length $O(s_W)$.
\end{lemma}

\begin{proof}
If $W$ is isolated there is at most one selected box, and the
assertion is immediate. Otherwise partition $W$ downwards,
stopping at a selected box, at the first box
in another region, or at the bottom. The leaves $L$ are incomparable,
so $\sum_L s_L\lesssim s_W$. Take one representative per leaf, using
the prescribed points, and a minimum spanning tree on these
representatives.

Consider its edges of length in $(u/2,u]$, $u$ dyadic. For $u\ge s_W$
only boundedly many edges occur, by the tree estimate in
Lemma~\ref{lem:MST} and $D(W)\le4s_W$. Take $u<s_W$ and endpoints
$v,w$. If either leaf has scale at least $u/100$, that endpoint is
in its boundary layer of width $u$. Otherwise let $Q$ contain $v$ with
$u\le s_Q<16u$. This box has been subdivided, so it is not isolated.
Both endpoints lie in $B_X(z_Q,10s_Q)$. The first test of
Lemma~\ref{lem:bad} connects them within $700u$ of $v$ in steps shorter
than $16\xi u$. If the chain stayed in $W$ and met only leaves of
scale below $u/100$, replacing points by representatives would give
steps shorter than $(16\xi+8/100)u<u/2$. Some step would cross the
cut of the given tree edge, contradicting minimality. The chain
therefore crosses the boundary of $W$ or enters a leaf of scale at
least $u/100$.

Charge the edge to that boundary. For a box $L$ charged at scale $u$
(including $L=W$), one endpoint is within $701u$ of a point of a
maximal $u$-separated net of the boundary layer of width $u$.
Each net point pays for boundedly many edges by Lemma~\ref{lem:MST}.
For $u\le s_L$ use the first bound of \eqref{eq:bd}. For
$s_L<u\le100s_L$ there are boundedly many scales and the layer lies
within $3u$ of $z_L$. Thus the total charge is $O(s_L)$.
Summing and traversing each edge twice gives the path.
\end{proof}

\section{Assigning finitely many coordinates}\label{sec:colour}

We prove that all requests satisfying \eqref{eq:inside} can be realized
with factor $1-3\tau$ in a bounded number of coordinates. Choose
constants in the following order. With $K,\eta$ from Section~\ref{sec:glue},
fix $H=10^5K$, $p=1/16$, a dyadic $B\ge10^6H/p$, and
$0<\rho<1/(10^5KB)$. Use $\xi$ from Proposition~\ref{prop:starts}.
The fraction $\kappa>0$ below will be small depending only on these
parameters and $A$, and the number of colours will be chosen last.

\subsection{Subdividing a region}

Call each region top an original start. We introduce additional starts
within a region, keeping the same function, and assign each request
to its nearest start $S$ above it, including its own box if applicable.
At $S$ set aside all requests with $s_Q>\rho s_S$. These lie within
boundedly many generations of $S$. In particular the sole possible
request of an isolated region is set aside.

Partition $S$ into maximal descendant boxes $W$ with
\begin{equation}\label{eq:Whitney}
 w=s_W\le\rho s_S,\qquad d(W,X\setminus S)>Hw .
\end{equation}
Use further singleton levels as needed. Such boxes cover $S$ since
$X$ is finite. Incomparability gives a constant $C_0$ depending only
on $A$ with
\begin{equation}\label{eq:sumw}
 \sum_{W\text{ in } S}w\le C_0s_S.
\end{equation}
For a request not set aside, assign it to the $W$ containing $x_Q$.
Then $r_Q\le w$. Indeed the box containing $x_Q$ at a scale
$w'\in[2s_Q/B,32s_Q/B)$ satisfies \eqref{eq:Whitney}, because
$p s_Q-4w'>Hw'$. The requests retained at $W$ will be one group
with $b_g=8w$, as their centres lie in $W$ and their other endpoints
are within $w$ of their centres.

Within a given start, give distinct auxiliary colours to boxes $W,W'$
whose distance is at most $64K\max(w,w')$. Boundedly many colours
suffice. If $w'\le w$ and $w'<w/64$, the parent of $W'$ passes the
scale bound but fails the distance bound of \eqref{eq:Whitney}.
Consequently $d(W,X\setminus S)\le64K w+(16H+64)w'<Hw$, impossible.
Thus neighbouring sizes are comparable, and \eqref{eq:box} and
packing bound the degree.

At $W$ we choose a primary colour and may create additional starts
$U$ in the same region, incomparable proper descendants of $W$ with
\begin{equation}\label{eq:split}
 \sum_{U\text{ added at }W}s_U\le\kappa w .
\end{equation}
Requests whose boxes are below such $U$ in the same region go there,
including requests at $U$. Their centres already belong to $W$.
Requests set aside at $S$ cannot move, since their scales exceed $w$.
Repeat the procedure at the new starts. A final colour records the
primary colour, the auxiliary colour and the parity of the number of
additional starts on the branch since the original start. Here and in
what follows ancestry refers to the tree, even when two successive
boxes have the same points.

\subsection{Two bounds independent of the choice of colours}

\begin{lemma}\label{lem:marked}
Assume $\kappa C_0\le1/2$ and \eqref{eq:split} at each step performed.
All starts together satisfy \eqref{eq:path}. Moreover choose any finite
collection of marks from the groups already retained, requiring only
that the $X$-balls of marks from the same group are pairwise disjoint.
The marks satisfy \eqref{eq:path}, uniformly in the choices, the number
of colours and the stage of the subdivision.
\end{lemma}

\begin{proof}
By \eqref{eq:sumw} and \eqref{eq:split}, below a start $S$ the scales of
all further starts of its own region sum to at most $s_S$ by a geometric
series. Fix $P,R,C$. If an original start has scale at most $R$ and
one of its starts contributes to \eqref{eq:path}, its centre is within
$(C+4)s_S$ of $P$, with $S$ the original start. Apply
Proposition~\ref{prop:starts}. In each remaining region stop at the
first starts of scale at most $R$. These stopping boxes, over all
these regions, are incomparable. Indeed, nesting in one region
contradicts first stopping, and if two regions occur along one branch,
the lower original start of scale greater than $R$ would have to lie
above the larger stopping box as well. Divide $P$ by cumulative length
into portions of scale $R$. In each portion \eqref{eq:box} and packing
bound the sum of nearby stopping scales by $O_C(R)$. Their subsequent
starts in the same region are covered by the geometric estimate.

Within one group the sum of the mark radii is $O(w)$ by
\eqref{eq:mixed}, since the centres lie in $W$ and the radii are
at most $8w$. Thus for starts of scale at most $32BR$, use
\eqref{eq:sumw} and the first assertion, increasing the path constant
and the cutoff by fixed factors. Consider starts $S$ with $s_S>32BR$.
A counted mark $(x_Q,t)$ has $s_Q\le Bt\le BR$. The ancestor of $Q$ at the common
scale in $[BR,16BR)$ has $S$ as its nearest start, since there is
no intervening start between $S$ and $Q$. In particular this
ancestor determines $S$, even when several requests use it. In each
portion of $P$ of scale $R$ only boundedly many such ancestors are
near enough to occur, by separation at that level. Thus only boundedly
many $S$ occur per portion.

For each such $S$ and portion, boxes $W$ of scale at most $R$ that
contribute have scale sum $O_C(R)$ by incomparability. Each contributing
larger $W$ contains a descendant at the common scale in $[R/16,R)$
meeting the $CR$-neighbourhood of the portion. Thus there are boundedly
many such $W$, and their counted marks cost $O_C(R)$ per group by
\eqref{eq:mixed} in a ball of radius $(C+2)R$ about a vertex.
Summation proves the lemma.
\end{proof}

\subsection{Choosing a primary colour}

Process original regions in increasing order of top scale, resolving
ties arbitrarily. Descendant regions are thus finished first. Within
one original region process a start before the additional starts it
creates.

Fix $S,W$ and a palette of $N$ primary colours. For colour $j$ test
each candidate request in $W$ at every mark $(x_Q,s)$,
$r_Q\le s\le8w$, against the groups of primary colour $j$ in previously
finished original regions. Use condition (ii) of Lemma~\ref{lem:glue}
with $\eta/2$ in place of $\eta$, ignoring the other colour components.
For each failed test we have a witnessing path and disjoint family of
small marks. Associate to it the ancestor $U$ of $Q$ with
\begin{equation}\label{eq:ancestor}
 Bs\le s_U<16Bs .
\end{equation}
Such a level exists since $Bs\ge s_Q$ and $16Bs\le128Bw<s_S$.
For each colour keep the maximal such boxes and one witness per box.
This is a finite selection even though the tests use a continuum of
radii. Let $L_j$ be their scale sum.

Each such $U$ meets $W$ at $x_Q$, so it is comparable with $W$.
If one contains $W$, it is the only maximal one for this colour and
$L_j\le128Bw$. Otherwise all are proper descendants of $W$. In this
case $W$ and the boxes $U$ belong to the same original region as $S$:
they lie between $S$ and their respective $Q$. By incomparability
$L_j=O(w)$, and by Lemma~\ref{lem:tour} all the witnessing centres
for this colour can be visited at cost $O(w)$. The latter holds also
in the one-box case.

For each witness all its small balls lie in
$B_X(x_Q,(4K+10)s)$. Select disjoint such enclosing balls greedily
in decreasing radius. For each selected ball, all boxes $U$ of
discarded balls assigned to it by intersection have centres within
$O_{B,K}(s)$ and scales at most $16Bs$. Their scales sum to $O(s)$
by incomparability. Thus the selected witnesses have total $s$ at
least a fixed multiple of $L_j$. Their small balls are disjoint in
$X$. Let $E_j$ be their union in $Y$ after shrinking these small radii
by a factor of three. Since $s\le8w\le8\rho s_S\le128\rho D$, the
lower bound of \eqref{eq:ambient} applies, giving
$\mu(E_j)\gtrsim L_j$.

Combine the tour of centres with the selected witness paths for colour
$j$, going to a vertex within $3s$ of each centre and traversing the
path in both directions. This gives one path $P_j$ of length $O(w)$
because the selected $s$ sum to at most $L_j/B$. All small marks of
this colour have centres within three of their own radii of $P_j$.

A previously retained group occurs for only one primary colour. All
its witness balls are disjoint in $X$ by the selection just made.
Thus Lemma~\ref{lem:marked} applies to the small marks across all colours.
For intersections where the smaller ball comes from $j$, each larger
ball of original radius $t$ has centre within $5t$ of $P_j$. Its mass
is charged at most once for this $j$, and the path estimate at $8w$
bounds the sum by $O(w)$. This also bounds the diagonal term, as in
Lemma~\ref{lem:single}. All supports lie in one ambient ball of radius
$O_K(w)$, since the witnessing centres belong to $W$. Consequently
\begin{equation}\label{eq:overlap}
 \copyeq{integral (sum_(j=1 to N) 1_(E_j))^2 dmu <= const N w, sum_(j=1 to N) L_j <= const sqrt(N) w}
 {\int\left(\sum_{j=1}^N\ind_{E_j}\right)^2\dd\mu\lesssim Nw,\qquad
 \sum_{j=1}^N L_j\lesssim\sqrt N\, w}
\end{equation}
by Cauchy--Schwarz. Empty witness sets contribute zero.

Choose $N$ large enough that some $j$ satisfies $L_j\le\kappa w$,
where $\kappa<1$. All its maximal $U$ are then proper descendants of
$W$. Make them additional starts, retaining at $W$ only the requests
outside those subtrees. All failed requests for $j$ are thereby removed,
since their boxes lie below the corresponding maximal ancestors.
Use primary colour $j$ on the retained group. Each subsequent move
descends strictly and the tree of requests is finite, so the procedure
terminates.

\subsection{Compatibility after later subdivisions}

Take marks $(x,s)$ and $(x',s')$ of distinct groups with the same final
colour and suppose
\begin{equation}\label{eq:close}
 s'\le s,\qquad d(x,x')\le6Ks .
\end{equation}
Use $S,W,Q$ and $S',W',Q'$ for the associated starts, partition boxes
and request boxes, respectively. Then $S'$ is a proper descendant of
$S$ and $s'<s/2$. Indeed, if $x'\notin S$ then
$d(x,x')>Hw\ge Hs/8$, impossible. Thus the two starts are comparable.
If $S'$ strictly contains $S$ in the tree, $Q'$ must be a strict
ancestor of $S$ by the nearest-start rule. This gives $s'\ge s_S/B$,
whereas $s\le8\rho s_S$. If the starts agree, the auxiliary colours
exclude distinct boxes because $6Ks\le48Kw$, and one box has just one
retained group. Hence $S'$ is below $S$. If $x\in S'$, then $Q$ must
be above $S'$, giving $s'\le8\rho s_{S'}\le8\rho B s$. Otherwise
$Hw'<d(x,x')\le6Ks$. Both give the strict scale separation asserted.

This proves condition (i) of Lemma~\ref{lem:glue}. Every small mark
in (ii) satisfies \eqref{eq:close} by the path length restriction.
Those in other original regions are in descendant regions and were
tested when the primary colour was chosen. Their total is at most
$\eta s/2$. In the same original region the equal parities force at
least two further subdivisions. Let $U$ be the first additional start
on the way from $S$ to $S'$, and let $V$ be the partition box at $U$
where the second additional start was made. Then $x'\in V$.
If $x\in U$ we have $s_U\le s_Q\le Bs$. Otherwise
$H s_V<d(x,x')\le6Ks$. Thus the possible boxes $V$ have scales $O(s)$ and centres
within $O(s)$ of $x$. The first additional starts $U$ below $S$
are incomparable, and the partition boxes for any one $U$ are
incomparable as well. Hence the distinct $V$ are incomparable.
Their scale sum is at most $C_1s$, for $C_1$ independent of $\kappa,N$.

At each such $V$ the next starts cost at most $\kappa s_V$, and with
all further starts in this region at most $2\kappa s_V$. At any start
$S'$ the small marks cost at most $8C_0s_{S'}$ by \eqref{eq:sumw},
since at most one per group is counted. Thus the remaining charge is
at most $16C_0C_1\kappa s$. We may fix $\kappa$ at the outset with
$\kappa C_0\le1/2$ and $16C_0C_1\kappa\le\eta/2$, and then choose $N$
in \eqref{eq:overlap}. This proves (ii). Lemma~\ref{lem:glue} gives
one coordinate per final colour.

The requests set aside occur within a fixed number of levels of starts,
with $r_Q$ comparable to $s_Q$. They satisfy \eqref{eq:path} by
Lemma~\ref{lem:marked}. Indeed each start has boundedly many such
descendants, and the distance and size cutoffs can be enlarged by
fixed factors to pass to the start. Lemma~\ref{lem:single} realizes
them in a separate bounded number of coordinates. This completes the
construction for \eqref{eq:inside}.

\subsection{Returning to every pair}

\begin{proof}[Proof of Theorem~\ref{th:embed}]
Fix $\tau$ with $7\tau<\epsilon$. For each dyadic $u$ with some
$u\le d(x,y)<2u$ choose a maximal $\tau u$-separated net and replace
the two endpoints by nearest net points $x',y'$. If $u>D/(8B)$,
use the distances to all these net points as coordinates. There are
boundedly many scales and boundedly many points per scale, and the
coordinate at $x'$ loses at most $2\tau u$.

For the remaining pairs, $d(x',y')$ lies between $(1-2\tau)u$ and
$(2+2\tau)u$. Choose $u'\in\{u/2,u,2u\}$ with
$u'\le d(x',y')<2u'$. Use scale $s=Bu'\le D/4$. Split the requests
by $u'/u$ and by the exponent of $u'$ modulo four. Thus levels in
each class fit a tree with scale ratio $16$. Further divide the
distinct net pairs at each level so that centres $x'$ are
$s$-separated and there is only one request per centre. This needs
boundedly many classes: within distance $s$ of any candidate centre
there are boundedly many $\tau u$-separated candidates, and each has
boundedly many possible partners, by \eqref{eq:mixed}. Use the same
finite list of class indices independently at every level.

For each resulting class start the maximal net at each level with all
the selected centres, taking $x_Q=x'$ and $y_Q=y'$. Complete the tree as in Section~\ref{sec:boxes}.
By \eqref{eq:box} the requests satisfy \eqref{eq:inside}. Apply the
construction just proved. For each original pair some coordinate has
\[
 |f(x)-f(y)|\ge(1-3\tau)d(x',y')-2\tau u
                    \ge(1-7\tau)d(x,y).
\]
All coordinates are $1$-Lipschitz. Their total number depends only on
$A,\epsilon$. Finite-sample compactness yields \eqref{eq:global}.
\end{proof}

\section{Preserving the distribution of lower densities}\label{sec:reg}

We finish the reduction by constructing a regular space without
attaching any sets of positive rectifiable length. For a compact
metric space $K$ of positive finite length, the distribution of its
lower density means the pushforward of $\HH^1|_K/\HH^1(K)$ by
$x\mapsto\den^1(K,x)$.

\begin{proposition}\label{prop:reg}
If such a $K$ satisfies \eqref{eq:mixed}, it is an isometric subset of
a compact space $Z$ with
\begin{equation}\label{eq:reg}
 \copyeq{c r <= H^1(B_Z(x,r)) <= C r for x in Z, 0 < r <= diam Z, H^1(Z) <= C diam Z}
 {c r\le\HH^1(B_Z(x,r))\le C r\quad(x\in Z,\ 0<r\le D(Z)),
 \qquad \HH^1(Z)\le C D(Z).}
\end{equation}
The constants depend only on $A$ and a positive lower bound on
$\HH^1(K)/D(K)$. The lower density distributions on $K$ and $Z$ are
equal. If $K$ is purely $1$-unrectifiable, so is $Z$.
\end{proposition}

\begin{proof}
Normalize $D(K)=1$ and write $\mu=\HH^1|_K$. First
$\mu(B_K(x,r))\lesssim_A r$ by covering with balls centred on maximal
$\epsilon$-separated subsets and letting $\epsilon\downarrow0$ in
\eqref{eq:mixed}. This also bounds $\mu(K)$.

\emph{Locating missing mass.}
Take nets on $K$ at scales $16,1,1/16,\ldots$ and use the nearest-parent
tree of Section~\ref{sec:boxes} with infinitely many levels. Each
centre has descendants at all finer levels by the inner-ball argument
in \eqref{eq:box}. Centres converge along a branch. Every point is
such a limit by taking finer net points approaching it and passing
to a diagonal subsequence of their ancestors. Different branches may
have the same limit. Incomparable centres are separated by at least
one quarter of the larger scale by the same nearest-parent argument.

Truncate at a finite depth and work up the tree, setting
\[
 b_Q=\sum_{U\ {\rm child\ of}\ Q}m_U,\qquad
 i_Q=\ind_{\{b_Q<s_Q/2\}},\qquad m_Q=b_Q+i_Qs_Q .
\]
Then $s_Q/2\le m_Q\lesssim_A s_Q$. To see the upper bound take the
first nodes with $i=1$ on each branch below and including $Q$. They
are incomparable, their masses are at most $3/2$ times their scales,
and their masses sum to $m_Q$. Use \eqref{eq:mixed} at the centre of
$Q$. Choose a diagonal subsequence along which $m_Q,i_Q$ converge at
every node. We retain the two bounds, the additive identity for $m_Q$
and $i_Q\in\{0,1\}$, without needing continuity of the test at equality.

List the nodes with $i_Q=1$ as $(z_j,s_j)$. The remaining mass in a
subtree is $m_Q$ minus the sum of these scales there. It is nonnegative
by finite truncation of the sum and is additive over children.
It defines a finite measure on the branch space by consistent cylinder
masses. To see countable additivity on the cylinder algebra before
extension, use compactness and the fact that cylinders are clopen.
Push this measure to $K$ by the limit map and denote it by $\lambda$.
At scale in $(r/16,r]$, $0<r\le1$, only boundedly many ancestors of
branches ending in $B_K(x,r)$ occur, since their centres are within
$3r$ of $x$ and separated at that scale. Thus $\lambda(B_K(x,r))
\lesssim_A r$ and covering by sets of small diameter gives
$\lambda\lesssim_A\mu$.

For constants $B_0,c_0>0$ depending only on $A$ we have
\begin{align}
 \sum_j s_j&\le B_0,\qquad
 \sum_{s_j\le r,\ d(z_j,x)\le r}s_j\le B_0r \quad(r>0),
 \label{eq:fillU}\\
 \mu(B_K(x,r/2))+
 \sum_{s_j\le r/8,\ d(z_j,x)\le r/2}s_j&\ge c_0r
                                      \quad(0<r\le1).
 \label{eq:fillL}
\end{align}
Use the root and the same bounded number of ancestors for
\eqref{eq:fillU}. For \eqref{eq:fillL} follow a branch ending at $x$
to the node of scale $r/128<s_Q\le r/8$. Its entire mass counts up to
a constant, since all descendant centres and limits are at distance
less than $4s_Q$ from $x$ and $\lambda\lesssim_A\mu$.

\emph{Copies at the selected locations.}
Choose $\delta>0$ depending only on $A$ so that $\delta B_0\le1/2$
and $33\delta\le1/2$. For a finite word $v$ in the indices $j$ put
$l_\varnothing=1$, $l_{vj}=l_v\delta s_j$. At word $v$ place a copy
of $l_vK$. The distance from its point $x$ to any point of the
$j$th child subtree is $l_v(d_K(x,z_j)+s_j)$. Distances between
different child subtrees $i,j$ are constant, equal to
$l_v(s_i+d_K(z_i,z_j)+s_j)$. Within a child apply the same rule
recursively.

On finite levels, induction gives a metric with subtree diameter at
most $33l_v$, since $s_j\le16$. Indeed, distances between pieces obey
the triangle inequality through their attachment points in $K$, and
the diameter $33l_{vj}$ bounding a child is at most $l_v s_j/2$.
Thus a detour outside a child cannot shorten a distance inside it.
The metrics agree on common parts. Take the completion $Z$.
It is compact: the diameters at depth $n$ tend uniformly to zero, and
at each node all but finitely many children are arbitrarily close to
its compact copy by \eqref{eq:fillU}. This gives finite covers at every
scale, by truncating first the depth and then the number of retained
children. Each point outside the copies follows an infinite branch,
since a fixed child subtree is positively separated from the rest and
a sequence visiting infinitely many different children approaches the
parent copy.

The depth-$n$ subtrees cover these remaining points at total diameter
at most $33(\delta\sum_j s_j)^n$. Hence they contribute no length.
The total length in the subtree at $v$ is $l_v M$ with
\[
 M=\frac{\mu(K)}{1-\delta\sum_j s_j}\le2\mu(K).
\]
In particular $1\le D(Z)\le33$ and $\HH^1(Z)=M$.

\emph{Ball bounds.}
For a point on the copy at $v$ and $0<r\le l_v$, count the part of
that copy in the ball of radius $r/2$ and all the children given by
\eqref{eq:fillL} at radius $r/l_v$. The entire corresponding child
subtrees are inside the $r$-ball and have masses $l_v\delta s_j M$.
This gives a lower bound $c' r$ within this subtree, using the lower
bound on $\mu(K)$.

For arbitrary $x\in Z$ and $0<r\le D(Z)$ descend along its branch until
$x$ belongs to the current copy or the next attachment distance is at
most $r/4$. There $l_v\ge\min(1/33,\delta/4)r$ and some point on the
copy is within $r/4$ of $x$. Apply the previous bound at radius
$\min(r/2,l_v)$. For the upper bound instead stop when the next
attachment distance is strictly less than $r$, or at the point's own
copy. The open ball cannot leave this subtree. It lies within $2r$
of a point on the current copy. That copy contributes $O_A(r)$ and
every contributing child has attachment distance at most $2r$ with
base in this same enlarged ball. By \eqref{eq:fillU} their total mass
is $O_A(r)$ as well.

Finally almost every point lies on a copy. Each copy is compact,
so \eqref{eq:lost} shows that the other copies change its ball mass
by $o(r)$ almost everywhere on it. Similarities preserve densities.
Each copy therefore has the same normalized distribution as $K$, and
the countable union preserves pure unrectifiability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:theta}]
By Theorem~\ref{th:smooth}, $\Theta\ge\theta_0>1/2$.
Fix $1<\lambda<2\Theta$ and choose a compact purely unrectifiable
space $F$ of positive finite length with $2\den^1(F,x)>\lambda$
almost everywhere. Select $K_0$ as in \eqref{eq:lowerF} and
\eqref{eq:upperF} with $0<\zeta<1/4$, using Lemma~\ref{lem:local}.
By \eqref{eq:lost} we can choose $x\in K_0$ and small $r>0$ such that
$K=K_0\cap\overline B(x,r)$ satisfies
\[
 \HH^1(K)\ge\lambda r/2,\qquad \HH^1(K)/D(K)\ge1/4 .
\]
In particular $3D(K)<r_0$, since $K\subset K_0$.
The density inequality persists almost everywhere on $K$ by another
application of \eqref{eq:lost}.

Condition \eqref{eq:mixed} holds on $K$ with $A=8$. For two or more
centres, put $R'=\min(R,D(K))$, so $r_i\le R'$. The disjoint open
balls in $F$ of radii $r_i/2$ about them have union of diameter at most
$3R'<r_0$. Thus $\lambda\sum_i r_i/2\le3(1+\zeta)R'$.
Use Proposition~\ref{prop:reg} to obtain a purely unrectifiable $Z$
with the same density distribution and absolute constants in
\eqref{eq:reg}.

The disjoint-ball argument now gives \eqref{eq:mixed} on $Z$ with an
absolute constant. Theorem~\ref{th:embed} followed by norm comparison
as in Section~\ref{sec:real} gives an embedding into some
$\ell_{2m}^N$ with distances, after scaling, between $d$ and $L d$
for any prescribed $1<L\le2$. The numbers $m,N$ depend only on $L$.
The bounds \eqref{eq:reg} persist with absolute constants, by ball
inclusion and length comparison. By \eqref{eq:transfer} the essential
infimum of the new lower density is at least $\lambda/(2L)$. For example, given $0<\epsilon<1$, first take
$L=1+\epsilon/2$ and choose $\lambda>1$ with
$\Theta-\epsilon/2<\lambda/2<\Theta$. Since $\Theta\le1$ by
Lemma~\ref{lem:local}, we have $\lambda/(2L)>\Theta-\epsilon$.
The dimension and even exponent can thus be fixed using $\epsilon$
alone. The opposite inequality
follows by inclusion of the classes. This gives equality of suprema
without requiring an extremizing space.
\end{proof}

\section{Calculation files}\label{sec:calculations}

Each of the following programs runs without arguments in Python~3.10
or later, with the standard library and assertions enabled. Only the
integer bounds for the ball estimate enter the proof. All inputs to
that calculation are specified in Section~\ref{sec:ball}.

\paragraph{The diameter and ball comparison.}
Run \texttt{python density.py}. The program checks the rational
bounds in the diameter estimate, derives the moments of $W$, and
reproduces Tables~\ref{tab:certificate} and~\ref{tab:short}. An independent
interval calculation for $G_5$ dispenses with the concavity argument.
It generates the Cantor endpoints by iterating
$t\mapsto(t+\xi)/4$, $\xi\in\{0,1\}$, from $1/3$. On each interval
$[a,b]\subset[1/3,4/3]$ of $v=u^2$ use the lower bound
\[
 \copyeq{sqrt(a) (Q(b) + (1/1024) sum_(w in A) (sqrt((1-bw/M)_+) + sqrt(1-bw/(4M))/2))}
 {\sqrt a\left(Q(b)+\frac{1}{1024}\sum_{w\in\mathcal A}
  \left(\sqrt{(1-bw/M)_+}+\tfrac12\sqrt{1-bw/(4M)}\right)\right).}
\]
The second factor decreases with $b$. Round each square root and
the final product down in units of $10^{-10}$. Starting with the
whole interval, bisect whenever the rounded bound is below
$1007957/10^6$. This gives $352$ terminal intervals of maximum
depth $19$. The smallest rounded bound is $10079570320$ units on
the interval of depth $18$ starting at $1/3+253047/2^{18}$.

\paragraph{Transport along two paths.}
Run \texttt{python cuts.py}. For $1\le |S|\le5$ the numbers of labelled
minimal systems in Lemma~\ref{lem:two}, with a fixed terminal and
unordered outgoing arcs, are $1,1,11,318,17334$. The program finds
paths from each vertex. For $|S|\le3$ it tests all $27$ path systems,
$m=2,3$, all multisets of starting vertices and all input-bichromatic
cuts up to colour reversal. Distinct symbols for departures, arrivals
and inputs allow arbitrary coincidences by giving the corresponding
symbols the same colour. There are $7\,177\,456$ tests of
\eqref{eq:colour}, including $2065$ equalities with right side $1/2$.
Whenever the right side is less than one the program also enumerates
the output tuples directly. On the six-point cycle in
Section~\ref{sec:glue} it tests feasibility by shortest paths.
Independence matters. With two opposite samples in one set, opposite
exits and colour-preserving arcs to the terminal, a shared exit choice
always yields a monochromatic output. Independent choices do so only
half the time.

\paragraph{Tents and changes of scale.}
Run \texttt{python scales.py}. For the two successive bases from 2
through 12 in Example~\ref{ex:equal} it checks $5929$ centre pairs.
The test of \eqref{eq:weights} covers $291$ tails. Continuing each
nine-bit word by zeros and by ones gives $523\,776$ unordered pairs
for the comparison before \eqref{eq:plane}, including $511$ pairs
representing the same real number. The program checks the identities
in \eqref{eq:opt} in $\mathbb Q(\sqrt{41})$ and encloses $\sqrt{41}$
between successive multiples of $10^{-12}$. For \eqref{eq:nearplane}
it also checks the squared distortion bound and the lower density
bound at $\eta=10^{-j}$ for $3\le j\le15$, with
$h=9\eta/10$, $\beta=2/25$ and an additional distortion
allowance $1+h^4$ for the finite-dimensional embedding.

For the tents the five choices are $\delta=h^2/2$ for
$h=1/80,1/12,1/5,1/4$, and $(h,\delta)=(3/10,1/20)$.
After normalizing $r=1$ we allow a change of phase of the geometric
progression. At fixed $A=A(T)$ put
$l=A/(1+\nu-\delta)-1$, $u=A/(2\nu)-1$ and $Z=A+s-1-\nu$.
Eliminating $B=T-1\in(l,u]$ from the four strict inequalities in
Lemma~\ref{lem:tent} gives, up to endpoints, the interval
\[
 \max(0,kZ,2l-Z,Z-2\nu u)<x<
                   \min(\delta,Z,2(1+\nu)u-Z).
\]
The program merges these intervals for $430$ tests per choice of
parameters, recovering the minimum extra length $k\delta$ in each
case. It tests both branches of \eqref{eq:fold} on $6000$ rational
inputs in all. The estimates for arbitrary paths, cuts, digits and
radii in the length results are proved independently of these tests.

\end{document}